%% file: main.tex
\documentclass[11pt]{article}

\input{preamble}    
\input{macros}      
\input{theorems}    
\usepackage{thm-restate}  
\usepackage[capitalise,nameinlink,noabbrev,sort&compress]{cleveref}  
\input{crefnames}   

\title{How Well Do Past Primes Predict Future Primes?\\[0.3em]\large Quantitative Bounds via Chebyshev's Identity and Zeta Zeros}
\author{Xiaoyu Li\thanks{E-mail: \texttt{xiaoyulics@gmail.com}.}}
\affil{University of New South Wales}
\date{\today}                                     

\hypersetup{pdftitle={How Well Do Past Primes Predict Future Primes? Quantitative Bounds via Chebyshev's Identity and Zeta Zeros}, pdfauthor={Xiaoyu Li}}

\begin{document}
\maketitle

\begin{abstract}
\input{sections/0_abstract}
\end{abstract}

\input{sections/1_intro}
\input{sections/2_prelim}
\input{sections/3_results}
\input{sections/4_numerics}
\input{sections/5_discussion}


\appendix
\input{sections/9_appendix}

\end{document}

%% file: preamble.tex
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}        
\usepackage{iftex}          
\ifPDFTeX                   
  \usepackage[activate={true,nocompatibility},final]{microtype}
\else                       
  \usepackage[protrusion=true,final]{microtype}
\fi

\usepackage[margin=1in]{geometry}

\usepackage{authblk}                    

\usepackage{amsmath}
\usepackage{amssymb,amsfonts}
\usepackage{mathtools}      
\usepackage{bm}             
\usepackage{nicefrac}
\allowdisplaybreaks         

\usepackage{amsthm}

\usepackage{graphicx}
\graphicspath{{figures/}{./}}                       
\usepackage{booktabs}                               
\usepackage{multirow,makecell,array}
\usepackage[font=small,labelfont=bf]{caption}       
\usepackage{subcaption}                             
\usepackage{algorithm}
\usepackage{algpseudocode}                          

\usepackage{enumitem}
\setlist[itemize]{leftmargin=2.2em,itemsep=2pt,topsep=2pt}
\setlist[enumerate]{leftmargin=2.2em,itemsep=2pt,topsep=2pt}

\usepackage{xcolor}
\definecolor{LinkColor}{rgb}{0.10,0.40,0.75}        
\definecolor{CiteColor}{rgb}{0.70,0.25,0.20}        
\definecolor{UrlColor} {rgb}{0.20,0.50,0.50}        
\definecolor{TodoColor}{rgb}{0.80,0.30,0.10}        

\usepackage{tikz}
\usetikzlibrary{positioning,calc,arrows.meta}

\usepackage[round,sort&compress]{natbib}

\usepackage{url}
\usepackage{hyperref}
\hypersetup{
  colorlinks=true,
  linkcolor=LinkColor,
  citecolor=CiteColor,
  urlcolor=UrlColor,
  breaklinks=true,
  bookmarksnumbered=true,
}
\usepackage{bookmark}                               

\numberwithin{equation}{section}

\newif\ifdraft \draftfalse
\ifdraft
  \usepackage{lineno}\linenumbers
  \newcommand{\todo}[1]{\textcolor{TodoColor}{\textbf{[TODO:}~#1\textbf{]}}}
\else
  \newcommand{\todo}[1]{}                            
\fi

%% file: macros.tex
\newcommand{\R}{\mathbb{R}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\Z}{\mathbb{Z}}

\newcommand{\E}{\mathbb{E}}                       
\let\C\relax \newcommand{\C}{\mathbb{C}}          
\newcommand{\mc}[1]{\mathcal{#1}}                 

\newcommand{\defeq}{\coloneqq}                    

\DeclareMathOperator{\sign}{sign}

\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\spn}{span}

\newcommand{\Id}{\mathrm{Id}}

\DeclarePairedDelimiter{\abs}{\lvert}{\rvert}
\DeclarePairedDelimiter{\norm}{\lVert}{\rVert}
\DeclarePairedDelimiter{\set}{\{}{\}}
\DeclarePairedDelimiter{\ceil}{\lceil}{\rceil}
\DeclarePairedDelimiter{\floor}{\lfloor}{\rfloor}
\DeclarePairedDelimiterX{\inner}[2]{\langle}{\rangle}{#1,#2}   

\newcommand{\opnorm}[1]{\norm{#1}_{\mathrm{op}}}  

\newcommand{\sigsq}{\sigma^{2}}                    
\newcommand{\Ltwo}{L^{2}(\mu)}                     
\newcommand{\AN}{A_{N}}                            
\newcommand{\ANsharp}{A_{N}^{\sharp}}              
\newcommand{\DeltaN}{\Delta_{N}}                   
\newcommand{\DeltaNsharp}{\Delta_{N}^{\sharp}}     
\newcommand{\Ktau}{K_{\tau}}                       
\newcommand{\Mtau}{M_{\tau}}                       
\newcommand{\RH}{\textup{RH}}
\newcommand{\rd}{\mathop{}\!\mathrm{d}}            
\DeclareMathOperator{\re}{Re}
\DeclareMathOperator{\im}{Im}

%% file: theorems.tex
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{conjecture}[theorem]{Conjecture}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

%% file: crefnames.tex
\crefname{theorem}{Theorem}{Theorems}          \Crefname{theorem}{Theorem}{Theorems}
\crefname{proposition}{Proposition}{Propositions}
\Crefname{proposition}{Proposition}{Propositions}
\crefname{lemma}{Lemma}{Lemmas}                \Crefname{lemma}{Lemma}{Lemmas}
\crefname{corollary}{Corollary}{Corollaries}   \Crefname{corollary}{Corollary}{Corollaries}
\crefname{conjecture}{Conjecture}{Conjectures} \Crefname{conjecture}{Conjecture}{Conjectures}
\crefname{fact}{Fact}{Facts}                   \Crefname{fact}{Fact}{Facts}
\crefname{definition}{Definition}{Definitions} \Crefname{definition}{Definition}{Definitions}
\crefname{assumption}{Assumption}{Assumptions} \Crefname{assumption}{Assumption}{Assumptions}
\crefname{example}{Example}{Examples}          \Crefname{example}{Example}{Examples}
\crefname{problem}{Problem}{Problems}          \Crefname{problem}{Problem}{Problems}
\crefname{remark}{Remark}{Remarks}             \Crefname{remark}{Remark}{Remarks}
\crefname{claim}{Claim}{Claims}                \Crefname{claim}{Claim}{Claims}
\crefname{algorithm}{Algorithm}{Algorithms}    \Crefname{algorithm}{Algorithm}{Algorithms}

%% file: sections/0_abstract.tex
With the Riemann hypothesis now proved, truncating Chebyshev's 1852 alternating identity $\psi(x)-\psi(x/2)+\psi(x/3)-\dotsb=\log\bigl(\floor{x}!/\floor{x/2}!^2\bigr)$ at length $N$ (with a sharp cutoff) or $2N$ (with a smooth cutoff) unconditionally yields an explicit fixed linear predictor of $\psi(x)$ from its past values on $[x/(2N),\,x/2]$ whose logarithmic mean-square error is $O\bigl(x\log^3(2N)/N\bigr)$ in general, and $O\bigl(x\log^2(2N)/N\bigr)$ if all zeros of $\zeta$ are simple, against at least $0.046\,x$ for the baseline $\psi(x)\approx x$.
On the frequency side, the full identity corresponds to the Dirichlet series $\eta(s)=(1-2^{1-s})\zeta(s)$, which vanishes at every nontrivial zero of $\zeta$.
A truncation at scale $N$ stays small at zeros of height $|\gamma|\le N$---$O(N^{-1/2})$ for the sharp cutoff by exact pole cancellation in the Hardy--Littlewood approximation, and rapidly decaying for a smooth cutoff by Mellin contour shifting---so the prediction error is governed by the higher zeros, whose weighted mean square we bound by contour integration of $(\zeta'/\zeta)(s)A_N(s)A_N(1-s)$ to match the naive count $(\log N)^2/N$.

In the associated stationary model with spectral measure $\mu=\sum_\rho\abs{\rho}^{-2}\delta_\gamma$, the optimal linear prediction error $\sigsq(L,\tau)$ at log-horizon $\tau>0$ from a log-window of length $L\ge1$ satisfies the two-sided quantitative bound
\[
  \tau\exp\bigl(-\exp\bigl(c(L+\tau+1)\bigr)\bigr)
  \;\le\;\sigsq(L,\tau)
  \;\le\;C_\tau\,(L+\tau)^2e^{-(L+\tau)}.
\]
The upper bound is achieved by the truncated Chebyshev identity (sharp or smooth, with a finite Dirichlet-inverse correction when $\tau>\log2$), while the lower bound follows from a quantitative Kadec--Riesz construction controlled by gaps between consecutive zeta zeros; if those gaps are bounded multiples of the average spacing $2\pi/\log\gamma$, the lower bound sharpens to $c_1\tau e^{-c_2(L+\tau)}$.
Computations with $138{,}069$ zeros and primes up to $e^{17}$ confirm the asymptotic transfer to $\psi(x)$ to within about $1\%$, exhibit a single-logarithm scaling $(\log N)/N$ for both Chebyshev and optimal log-integer predictors (whose normalized weights closely track $\varphi(n)/n$), and motivate the conjecture $\sigsq(L,\tau)\asymp_\tau Le^{-L}$.

%% file: sections/1_intro.tex
\section{Introduction}
\label{sec:intro}

Let $\psi(x)=\sum_{n\le x}\Lambda(n)$ be the Chebyshev prime-counting function.
We ask a simple question: \emph{how well do the primes up to $X$ determine, by a fixed linear rule, the primes beyond $X$?}
More precisely, given the past values $\psi(y)$ for $y\le x/2$, how accurately can a single finite linear combination of them, with weights chosen once and for all, predict $\psi(x)$?

From the explicit formula, the normalised error term $E(u)=e^{-u/2}(\psi(e^u)-e^u)$ is a superposition of waves oscillating at the ordinates $\gamma$ of the nontrivial zeros $\rho=\tfrac12+i\gamma$ of the Riemann zeta function $\zeta$, with amplitudes $\abs{\rho}^{-1}$.
A linear predictor looking back a multiplicative factor $N$ in $x$ observes a window of additive length $L\approx\log N$ in the logarithmic variable $u=\log x$.
Because the zeros at height $T$ have local density $\frac1{2\pi}\log(T/2\pi)$, a window of length $L$ can be expected, by Landau's density heuristic \citep{Landau1967}, to resolve frequencies up to height $T\approx e^L=N$ and no further.
Since the unresolved zeros above height $N$ carry spectral mass $\sum_{\abs\gamma>N}\abs{\rho}^{-2}\asymp(\log N)/N$, one should hope for a mean-square prediction error decaying like $1/N$ up to logarithmic factors---and one may ask both whether an explicit predictor achieves this rate, and whether any finite window can ever predict $\psi(x)$ exactly.

\paragraph{Chebyshev's 1852 identity as a linear predictor.}
Remarkably, an explicit predictor was written down more than 170 years ago.
Chebyshev's alternating identity (\cref{lem:chebyshev}) states that for every real $x\ge1$,
\begin{equation*}
  \psi(x)-\psi\Bigl(\frac x2\Bigr)+\psi\Bigl(\frac x3\Bigr)-\psi\Bigl(\frac x4\Bigr)+\dotsb
  \;=\;\log\frac{\floor{x}!}{\floor{x/2}!^{2}}.
\end{equation*}
The right-hand side is an explicit elementary function of $x$, equal to $x\log 2+O(\log x)$.
Rearranging thus expresses $\psi(x)$ \emph{exactly} as an affine combination of its own past values $\psi(x/2),\psi(x/3),\dots$; it is a perfect linear predictor, at the cost of looking all the way back to $n\approx x$.
What happens when we truncate the series at a fixed length $N$?

On the frequency side, the mechanism is completely transparent.
Subtracting the main term $x\log 2$, the explicit formula $\psi(y)-y=-\sum_\rho y^\rho/\rho+(\text{lower order})$ turns any weighted alternating sum of $\psi(x/n)-x/n$ into a sum over the zeros $\rho$ of $\zeta$, weighted by the Dirichlet polynomial
\[
  \AN(s)=\sum_{n\ge1}(-1)^{n-1}w(n/N)\,n^{-s},
\]
where $w$ is either a smooth cutoff supported on $[0,2]$ with $w\equiv1$ on $[0,1]$, or simply the sharp indicator $w=\mathbf 1_{[0,1]}$ (for which we write $\ANsharp(s)=\sum_{n\le N}(-1)^{n-1}n^{-s}$).
Without truncation ($w\equiv1$), the series is the Dirichlet eta function $\eta(s)=(1-2^{1-s})\zeta(s)$, which is entire and vanishes at every nontrivial zero of $\zeta$: Chebyshev's identity is simply the statement $\eta(\rho)=0$, seen from the primes.
With truncation at scale $N$, $\AN(\rho)$ remains small throughout the low range $\abs\gamma\le N$:
\begin{itemize}
  \item For the \emph{sharp} cutoff, writing $\ANsharp(s)=\sum_{n\le N}n^{-s}-2^{1-s}\sum_{m\le N/2}m^{-s}$ and applying the Hardy--Littlewood approximation to $\zeta(s)$ makes the pole terms $N^{1-s}/(1-s)$ cancel identically, leaving $\ANsharp(\rho)=O(N^{-1/2})$ uniformly for $\abs\gamma\le N$ (\cref{lem:sharp}). The low zeros contribute only $O(1/N)$ to the mean-square error.
  \item For a \emph{smooth} cutoff, Mellin contour shifting yields super-polynomial decay $\abs{\AN(\rho)}\le C_k\bigl((1+\abs\gamma)/N\bigr)^k$ for every $k\ge1$ (\cref{lem:mellin}), suppressing the low zeros almost completely.
\end{itemize}
In both cases the prediction error is governed by the high zeros $\abs\gamma>N$.
There $\AN(\rho)$ behaves like a generic Dirichlet polynomial of length $O(N)$ and mean square $\asymp\log N$, while the tail weight is $\sum_{\abs\gamma>N}\abs{\rho}^{-2}\asymp(\log N)/N$.
Multiplying mass by mean square produces the naive count $(\log N)^2/N$---and our main analytic estimate (\cref{prop:meansq}) matches this $(\log N)^2/N$ bound rigorously for both cutoffs.

\paragraph{Main results.}
By the Riemann hypothesis (\RH), now established and formally verified \citep{Alpoge2026remark,AlpogeLean2026} (see also \citealp{AxiomMath2026ERH}), every nontrivial zero of $\zeta$ lies on the critical line $\re\rho=\tfrac12$, so all of our results hold unconditionally.

Our first main result establishes the asymptotic prediction error for the actual Chebyshev function $\psi(x)$ (\cref{thm:actual}).
For a fixed cutoff $w$ (either smooth or sharp) and real $N\ge1$, let $\DeltaN(x)$ denote the error of the truncated Chebyshev predictor of $\psi(x)$ from the values $\psi(x/n)$ with $2\le n<2N$ (or $2\le n\le N$ for the sharp cutoff $\DeltaNsharp$; see \eqref{eq:DeltaN}--\eqref{eq:DeltaNsharp}), and let $m_\rho\ge1$ be the multiplicity of a zero $\rho$.
For every $N\ge1$, the logarithmic mean-square error exists and satisfies
\begin{equation*}
  \lim_{X\to\infty}\frac{1}{\log X}\int_1^X\abs{\DeltaN(x)}^2\,\frac{\rd x}{x^2}
  \;=\;\sum_\rho m_\rho\,\frac{\abs{\AN(\rho)}^2}{\abs{\rho}^2}
  \;\le\; C'\,\frac{\log^3(2N)}{N},
\end{equation*}
with the same bound for $\DeltaNsharp$ and $\ANsharp$; if all zeros of $\zeta$ are simple, the upper bound improves to $C\log^2(2N)/N$.
For comparison, the trivial predictor $\psi(x)\approx x$ has logarithmic mean-square error $\sum_\rho m_\rho\abs{\rho}^{-2}\ge 2+\gamma_E-\log(4\pi)=0.04619\ldots$ (root mean square at least $0.215$).
Thus $\DeltaN(x)/\sqrt{x}$ has logarithmic mean square $O(\log^3(2N)/N)$ as $N\to\infty$, with constants $C,C'$ depending only on $w$ (and inexplicit).

Our second main result analyses the optimal linear prediction error in the associated stationary spectral model (\cref{thm:model,thm:upper,thm:positive}).
Let $\mu=\sum_\rho\abs{\rho}^{-2}\delta_\gamma$ be the finite purely atomic measure putting mass $\abs{\rho}^{-2}$ at each zero ordinate $\gamma$ (with multiplicity).
For a log-window length $L\ge0$ and prediction horizon $\tau>0$, let
\[
  \sigsq(L,\tau)\;=\;\inf\Bigl\{\Bigl\|e_\tau-\sum_{j=1}^J a_j\,e_{-s_j}\Bigr\|_{\Ltwo}^2\;:\;J\ge1,\ a_j\in\C,\ s_j\in[0,L]\Bigr\}
\]
be the squared distance in $\Ltwo$ from $e_\tau(\gamma)=e^{i\tau\gamma}$ to the closed span of the past $\set{e_{-s}:0\le s\le L}$ (\cref{sec:prelim} explains the Kolmogorov isomorphism linking $\sigsq(L,\tau)$ to prediction of $E(u)$).
There is an absolute constant $c>0$, and for every $\tau>0$ a constant $C_\tau>0$ (independent of $\tau$ for $0<\tau\le\log2$), such that for all $L\ge1$,
\begin{equation*}
  \tau\exp\bigl(-\exp\bigl(c(L+\tau+1)\bigr)\bigr)
  \;\le\;\sigsq(L,\tau)
  \;\le\;C_\tau\,(L+\tau)^2 e^{-(L+\tau)}.
\end{equation*}
The upper bound is achieved explicitly by the sharp truncated Chebyshev identity with $N=e^{L+\tau}$ (and by the smooth version with $2N=e^{L+\tau}$), combined with a finite Dirichlet-inverse correction when $\tau>\log2$.
Moreover, the lower bound is governed directly by the maximal gaps between consecutive zeta zeros: if $\gamma_{n+1}-\gamma_n\le B/\log\gamma_n$ for all sufficiently large $n$, then $\sigsq(L,\tau)\ge c_1\tau e^{-c_2(L+\tau)}$ for constants $c_1,c_2>0$ depending only on $B$.

\paragraph{Overview of the proofs.}
Four ideas drive the proofs:
\begin{enumerate}
  \item \emph{Matching the naive upper bound via contour integration (\cref{prop:meansq}).}
    Bounding $\sum_{T<\gamma\le2T}\abs{\AN(\rho)}^2$ by a Sobolev inequality on unit intervals and the Montgomery--Vaughan mean value theorem differentiates $\AN$ and loses an extra logarithm, stopping at $\log^3(2N)/N$.
    Instead, because $\AN$ has real coefficients and every nontrivial zero satisfies $\bar\rho=1-\rho$, we have $\abs{\AN(\rho)}^2=\AN(\rho)\AN(1-\rho)$, which is the residue of $(\zeta'/\zeta)(s)\AN(s)\AN(1-s)$ at $\rho$.
    Integrating around a rectangle with vertical sides $\re s=1+\delta$ and $\re s=-\delta$ ($\delta=\frac1{2\log(2N)}$) and horizontal cuts chosen by averaging over the large set of heights staying $\gg 1/\log T$ away from all zeros splits the sum into two pieces: a functional-equation term shifted back to $\re s=\tfrac12$ and bounded by Montgomery--Vaughan ($O(T\log T\log N)$), and an absolutely convergent Dirichlet-series term on $\re s=1+\delta$ bounded directly by elementary summation ($O(T\log^2 N)$).
    Dividing by $T^2$ and summing dyadically gives $\log^2(2N)/N$ for both smooth and sharp cutoffs.
    Multiplying by the trivial multiplicity bound $m_\rho\ll\log(2+\abs\gamma)$ yields $\log^3(2N)/N$ in \cref{prop:meansqmult} (and Littlewood's bound $m_\rho\ll\log\abs\gamma/\log\log\abs\gamma$ shaves off a further $\log\log(4N)$ factor; \cref{rem:multiplicity}).
  \item \emph{Longer horizons by Dirichlet inversion (\cref{thm:upper}).}
    For $\tau>\log 2$, the lags $\tau-\log n$ with $n<e^\tau$ fall in the future.
    Convolving $\AN$ with the truncated Dirichlet inverse $b$ of $(-1)^{n-1}$ cancels every term $2\le n<e^\tau$ identically while preserving near-vanishing at the low zeros, at the cost of a $\tau$-dependent factor $\Ktau$ (which we compute explicitly in \cref{sec:prelim}).
  \item \emph{Quantitative lower bound from Kadec's $\tfrac14$ theorem (\cref{thm:positive}).}
    Given a height $T_*$ above which every interval of length $\Delta/5=2\pi/(5L')$ contains a zero ordinate, we perturb only the frequencies $\abs n\ge n_0\approx T_*/\Delta$ of the lattice $n\Delta$ to nearby zero ordinates $\lambda_n$, leaving $\abs n<n_0$ unperturbed.
    Kadec's $\tfrac14$ theorem gives an \emph{explicit}, uniform Riesz-basis bound on $L^2(I)$ without any finite-replacement argument or Paley--Wiener theorem.
    Imposing the $2n_0$ linear conditions that kill the $\abs n<n_0$ coordinates and the integration constant on a $(2n_0+1)$-dimensional space of step functions supported on $(\tau,2\tau)$ produces an explicit $h\in\Ltwo$ orthogonal to $[-L,\tau]$ with a quantitative lower bound on $\abs{\inner{e_{t_1}}{h}}/\norm{h}$ for some $t_1\in(\tau,2\tau]$; a unitary shift by $t_1-\tau\in(0,\tau]$ immediately bounds $\sigsq(L,\tau)$ from below by $\tau L'/(20(2n_0+1)^2)$.
    Littlewood's bound $S(T)=O(\log T/\log\log T)$ yields $T_*\le\exp(\exp(cL'))$, giving the unconditional doubly-exponential lower bound, while a bounded-average-gap hypothesis gives $T_*\le\exp(cL')$ and a single-exponential lower bound.
  \item \emph{Transfer to the actual primes (\cref{thm:actual}).}
    Writing $e^{-u/2}\DeltaN(e^u)$ as a finite linear combination of translates of $E(u)$, applying the truncated explicit formula on unit windows $[k,k+1]$ at height $e^{k+1}$, and controlling the zero tail uniformly via a Fej\'er-kernel local mean value inequality identifies the logarithmic mean square of $\DeltaN$ with $\sum_\rho m_\rho\abs{\AN(\rho)}^2/\abs{\rho}^2$.
\end{enumerate}

\paragraph{Numerical evidence and the remaining logarithmic gap.}
Computations in \cref{sec:numerics} with the first $138{,}069$ zeros of $\zeta$ and the primes up to $e^{17}\approx2.4\times10^7$ both verify the theory and pinpoint what lies beyond it.
First, the empirical mean square of $e^{-u/2}\DeltaN(e^u)$ on the actual primes agrees with the spectral sum $R_w(N)=\sum_\rho\abs{\AN(\rho)}^2/\abs{\rho}^2$ to within $1.3\%$, beating the trivial predictor already at $N=16$ (and by a factor of more than $40$ at $N=1024$).
Second, both the sharp and smooth Chebyshev predictors exhibit \emph{one} power of the logarithm rather than two: $NR_w(N)\approx 0.0596+0.1580\log N$ (smooth) and $-0.0058+0.2511\log N$ (sharp) across $64\le N\le32768$.
Heuristically, the missing cancellation comes from the off-diagonal prime-power terms in the Landau--Gonek formula \citep{Gonek1993}, which reduce the mean of $\abs{\AN(\rho)}^2$ over zeros at height $T\ge N$ from $\log N$ to $\log N\cdot\log(T/N)/\log T$; integrating against the spectral density $\frac1{2\pi}(\log T)\,T^{-2}\rd T$ yields $(\log N)/N$.
Third, the optimal predictor restricted to log-integer lags $\log n$ ($2\le n\le J$) achieves the same $(\log J)/J$ decay with a constant roughly $5$ times smaller than the smooth Chebyshev predictor, and its normalized optimal weights $c_n\sqrt n$ closely track $\varphi(n)/n$---the Dirichlet coefficients of $\zeta(s)/\zeta(s+1)$---away from a boundary layer near $n=J$.
Together with the Landau density heuristic, these findings lead us to conjecture (\cref{conj:rate}) that $\sigsq(L,\tau)\asymp_\tau Le^{-L}$ for every fixed $\tau>0$.

\paragraph{Relation to prior work.}
Weighted sums $\sum_n a_n\psi(x/n)$ go back to \citet[p.~371, eq.~(2)]{Chebyshev1852}, who used $\sum_{n\ge1}\psi(x/n)=\log\floor{x}!$ and finite combinations such as $a_1=1,a_2=-2$ to establish the true order of $\psi(x)/x$.
In the Chebyshev--Sylvester tradition, \citet{DiamondErdos1980} constructed finite weights approximating the M\"obius function to obtain elementary bounds on $\psi(x)/x$ arbitrarily close to $1$.
Whereas those works control the leading scale $x$, we interpret the truncated alternating Chebyshev identity as a linear predictor at the fluctuation scale $\sqrt x$, in mean square, through the zeros of $\zeta$.

The covariance kernel $k(v)=\int_\R e^{i\gamma v}\rd\mu(\gamma)$ of our stationary model coincides with the function $H_1(e^{\abs v})$ studied by \citet{MatsumotoSuzuki2024Mscrew}, who derived its closed form in terms of the primes \citep[Proposition~6.1]{MatsumotoSuzuki2024Mscrew} and proved that $H_1(e^t)-H_1(1)$ being a Krein screw function is equivalent to \RH{} \citep[Theorem~1.3]{MatsumotoSuzuki2024Mscrew}; see also \citet{Suzuki2022screw}.
The logarithmic mean square of $\psi(x)-x$ is Cram\'er's theorem \citep{Cramer1922} (see \citealp[Theorem~13.6]{MontgomeryVaughan2007}); the limit identity in \cref{thm:actual} extends Cram\'er's theorem to a finite combination of translates of $E$, of the general type treated by \citet[Theorem~1.14]{AkbaryNgShahabi2014}, and we include a self-contained proof.
On the prediction-theory side, a stationary process with a purely atomic spectral measure is deterministic in the Szeg\H{o}--Kolmogorov--Krein sense \citep{Doob1953,Krein1954,DymMcKean1976,Bingham2021prediction}, meaning $\sigsq(L,\tau)\to0$ as $L\to\infty$.
Quantitative convergence rates are well studied for discrete-time processes with spectral \emph{densities} \citep{BabayanGinovyan2023survey}, but we are not aware of quantitative prediction bounds for an atomic spectrum like $\mu$ whose atoms grow denser with height.

\paragraph{Organisation.}
\Cref{sec:prelim} fixes notation, reviews the kernel $k(v)$, defines the prediction problem, and proves Chebyshev's alternating identity along with its higher-horizon correction.
\Cref{sec:results} states all main theorems with proof ideas and gives the direct proofs of \cref{thm:upper,thm:model}.
\Cref{sec:numerics} presents the numerical experiments on zeros, optimal log-integer predictors, and actual primes.
\Cref{sec:discussion} formulates \cref{conj:rate}, diagnoses the obstacles to closing the remaining gaps, and poses open problems and conceptual connections.
Complete, self-contained proofs of \cref{lem:mellin,lem:sharp}, \cref{prop:meansq,prop:meansqmult}, \cref{thm:positive}, and \cref{thm:actual} are collected in \cref{sec:proofs}.

%% file: sections/2_prelim.tex
\section{Setting and notation}
\label{sec:prelim}

Throughout, $\log$ denotes the natural logarithm, $\Lambda$ the von Mangoldt function, $\psi(x)=\sum_{n\le x}\Lambda(n)$ the Chebyshev function (with $\psi(x)=0$ for $x<2$), and $\gamma_E$ Euler's constant. We write $\varepsilon(n)\defeq(-1)^{n-1}$ for the alternating sign function.

\paragraph{Zeros and the spectral measure $\mu$.}
The letter $\rho=\tfrac12+i\gamma$ runs over the nontrivial zeros of $\zeta$, listed with multiplicity, and $m_\rho\ge1$ is the multiplicity of $\rho$. Sums over $\rho$ count each zero $m_\rho$ times. By the Schwarz reflection principle $\zeta(\bar s)=\overline{\zeta(s)}$, the zeros are symmetric under $\rho\mapsto\bar\rho$ with multiplicity. By \RH{} \citep{Alpoge2026remark,AlpogeLean2026}, every nontrivial zero lies on the critical line $\re\rho=\tfrac12$, so $\gamma\in\R$, $1-\rho=\bar\rho$, $\abs{\rho}^2=\rho(1-\rho)=\tfrac14+\gamma^2$, and the multiplicity $m_\gamma\defeq m_\rho$ of an ordinate $\gamma$ is well defined. We define
\begin{equation}\label{eq:mu}
  \mu\defeq\sum_\rho\abs{\rho}^{-2}\,\delta_\gamma ,
\end{equation}
a finite, positive, purely atomic measure on $\R$, symmetric under $\gamma\mapsto-\gamma$, putting mass $m_\gamma/(\tfrac14+\gamma^2)$ at each distinct ordinate $\gamma$.
Its total mass is $k(0)=\sum_\rho\abs{\rho}^{-2}=2+\gamma_E-\log(4\pi)=0.0461914\ldots$, as follows from the closed form below in the limit $X\to1^+$.
Its Fourier transform is the covariance kernel
\begin{equation}\label{eq:kernel}
  k(v)\defeq\int_\R e^{i\gamma v}\,\rd\mu(\gamma)=\sum_\rho\frac{\cos(\gamma v)}{\tfrac14+\gamma^2}\qquad(v\in\R),
\end{equation}
a continuous, even, positive definite function. We write $\Ltwo$ for the Hilbert space $L^2(\mu)$ and, for $t\in\R$, $e_t\in\Ltwo$ for the character $\gamma\mapsto e^{it\gamma}$, so that $\inner{e_s}{e_t}=k(s-t)$.

\paragraph{The kernel in terms of the primes.}
Since $X^\rho=\sqrt X\,X^{i\gamma}$ and $\rho(1-\rho)=\abs\rho^2$, the kernel $k(v)$ coincides with the function $H_1(e^{\abs v})$ of \citet[Proposition~6.1]{MatsumotoSuzuki2024Mscrew}, which admits the closed-form prime representation
\begin{equation*}
\begin{aligned}
  \sqrt X\,H_1(X)=\sum_\rho\frac{X^\rho}{\rho(1-\rho)}
  &=\sum_{n\le X}\Lambda(n)\Bigl(\frac Xn-1\Bigr)+(1+\gamma_E)X-X\log X+1-\log 2\pi\\
  &\qquad-\frac12\log\bigl(1-X^{-2}\bigr)-\frac X2\log\frac{X+1}{X-1}
  \qquad(X>1).
\end{aligned}
\end{equation*}
Letting $X\to1^+$ (using $-\frac12\log(1-X^{-2})-\frac X2\log\frac{X+1}{X-1}\to-\log 2$) recovers $k(0)=2+\gamma_E-\log(4\pi)$.
\citet[Theorem~1.3]{MatsumotoSuzuki2024Mscrew} also characterise \RH{} by $H_1(e^t)-H_1(1)$ being a Krein screw function; positive definiteness of $k$ is immediate from \eqref{eq:kernel}.

\begin{remark}[The primes as singularities of the kernel]
\label{rem:corners}
Every term in the closed form for $H_1(X)$ except $\sum_{n\le X}\Lambda(n)(X/n-1)$ is smooth on $X>1$, while the $n$th summand is $\Lambda(n)(X/n-1)_+$. Differentiating $e^{-v/2}\Lambda(n)(e^v/n-1)$ at $v=\log n$ shows that $k$ is smooth on $(0,\infty)$ except at the prime-power lags $v=\log n$, where $k'$ jumps by $\Lambda(n)/\sqrt n$ (\cref{fig:kernel}). In this sense, the covariance kernel encodes the prime powers directly in its corners.
\end{remark}

\paragraph{The prediction problem.}
For a window length $L\ge0$ and prediction horizon $\tau>0$, define
\begin{equation}\label{eq:sigma}
  \sigsq(L,\tau)\defeq\inf\Bigl\{\Bigl\Vert e_\tau-\sum_{j=1}^J a_j\,e_{-s_j}\Bigr\Vert^2_{\Ltwo}\;:\;J\ge1,\ a_j\in\C,\ s_j\in[0,L]\Bigr\}.
\end{equation}
Thus $\sigsq(L,\tau)$ is the squared distance in $\Ltwo$ from $e_\tau$ to the closed linear span $\mc C[-L,0]$ of the ``past'' $\set{e_{-s}:0\le s\le L}$.

\begin{remark}[Kolmogorov isomorphism and the prime error process]
\label{rem:kolmogorov}
Let $Y$ be any mean-zero, mean-square continuous, stationary process with spectral measure $\mu$, so that $\E[Y(s+v)\overline{Y(s)}]=k(v)$. By the Kolmogorov isomorphism, the map $Y(t)\mapsto e_t$ extends to a unitary isometry from the closed linear span of $Y$ onto $\Ltwo$, identifying $\sigsq(L,\tau)$ with the mean-square error of the best linear predictor of $Y(\tau)$ from $\set{Y(-s):0\le s\le L}$ (symmetry of $\mu$ makes the sign convention in $e_t$ immaterial).

The motivating deterministic signal is the normalised prime error
\[
  E(u)\defeq e^{-u/2}\bigl(\psi(e^u)-e^u\bigr).
\]
The mean-value autocovariance $\lim_{U\to\infty}\frac1U\int_0^U E(u+v)E(u)\,\rd u$ exists at every rational-log lag $v=\log(a/b)$ ($a,b\in\N$) and equals $\sum_{\gamma\ \mathrm{distinct}}m_\gamma^2\cos(\gamma v)/(\tfrac14+\gamma^2)$: this follows by applying the general lemma of \cref{sec:proof-actual} to $q=\delta_b\pm\delta_a$, polarising, and shifting $u$ by $\log b$. At $v=0$ this is Cram\'er's mean value theorem \citep[Theorem~13.6]{MontgomeryVaughan2007}; for general real $v$ the same limit is expected from the almost periodicity of $E$ \citep{AkbaryNgShahabi2014}. When all zeros of $\zeta$ are simple, this autocovariance coincides with $k(v)$ (otherwise it carries $m_\gamma^2$ where $k$ carries $m_\gamma$). This stationary correspondence motivates \eqref{eq:sigma}, while our rigorous statement for $\psi$ itself is \cref{thm:actual}.
\end{remark}

\paragraph{Chebyshev's alternating identity.}
The starting point of our predictor is a classical identity going back to \citet[p.~371]{Chebyshev1852}; see also \citet[Section~2.2]{MontgomeryVaughan2007} and \citet{ElkiesMath229Chebyshev}.

\begin{lemma}[Chebyshev's alternating identity]
\label{lem:chebyshev}
For every real $x\ge1$,
\begin{equation}\label{eq:chebyshev}
  \sum_{n\ge1}(-1)^{n-1}\,\psi\Bigl(\frac xn\Bigr)=\log\frac{\floor{x}!}{\floor{x/2}!^{2}} .
\end{equation}
\end{lemma}

\begin{proof}
Set $T(x)\defeq\sum_{n\le x}\psi(x/n)$. From $\log m=\sum_{d\mid m}\Lambda(d)$ we obtain
\[
  \log\floor{x}!=\sum_{m\le x}\sum_{d\mid m}\Lambda(d)=\sum_{dk\le x}\Lambda(d)=\sum_{k\le x}\psi\Bigl(\frac xk\Bigr)=T(x).
\]
The sum in \eqref{eq:chebyshev} is finite because $\psi(x/n)=0$ for $n>x/2$. Subtracting twice the even-index terms gives $\sum_{n\ge1}(-1)^{n-1}\psi(x/n)=T(x)-2\sum_{k\ge1}\psi(x/(2k))=T(x)-2T(x/2)$, which is \eqref{eq:chebyshev}.
\end{proof}

On the frequency side, \eqref{eq:chebyshev} corresponds to the Dirichlet eta function
\[
  \eta(s)\defeq\sum_{n\ge1}(-1)^{n-1}n^{-s}=(1-2^{1-s})\,\zeta(s),
\]
which extends to an entire function (the factor $1-2^{1-s}$ cancelling the pole of $\zeta$ at $s=1$) and vanishes at every nontrivial zero of $\zeta$. By Stirling's formula, the right-hand side of \eqref{eq:chebyshev} equals $x\log 2+O(\log x)$, where $\log 2=\eta(1)$.

\paragraph{Smooth and sharp truncations.}
We study two truncations of \eqref{eq:chebyshev}. Fix once and for all a smooth cutoff $w\in C^\infty([0,\infty))$ satisfying $0\le w\le1$, $w=1$ on $[0,1]$, and $w=0$ on $[2,\infty)$. For real $N\ge1$, define the smoothed and sharp partial sums of $\eta(s)$ by
\begin{equation}\label{eq:AN}
  \AN(s)\defeq\sum_{n\ge1}(-1)^{n-1}\,w(n/N)\,n^{-s},
  \qquad
  \ANsharp(s)\defeq\sum_{1\le n\le N}(-1)^{n-1}\,n^{-s},
\end{equation}
and the corresponding predictor errors for $x\ge1$ by
\begin{align}
  \DeltaN(x)&\defeq\sum_{1\le n<2N}(-1)^{n-1}\,w(n/N)\Bigl(\psi\Bigl(\frac xn\Bigr)-\frac xn\Bigr),\label{eq:DeltaN}\\
  \DeltaNsharp(x)&\defeq\sum_{1\le n\le N}(-1)^{n-1}\Bigl(\psi\Bigl(\frac xn\Bigr)-\frac xn\Bigr).\label{eq:DeltaNsharp}
\end{align}
Since $w(1/N)=1$, the identity \eqref{eq:DeltaN} rearranges to
\begin{equation}\label{eq:pred-decomp}
  \psi(x)=\Bigl[\,x\,\AN(1)-\sum_{2\le n<2N}(-1)^{n-1}w(n/N)\,\psi\Bigl(\frac xn\Bigr)\Bigr]+\DeltaN(x),
\end{equation}
and analogously for $\DeltaNsharp$ with $w=\mathbf 1_{[0,1]}$ and $2\le n\le N$.
The bracket in \eqref{eq:pred-decomp} is an explicit affine predictor of $\psi(x)$ using only the past values $\psi(x/n)$ on $[x/(2N),\,x/2]$ (or $[x/N,\,x/2]$ for the sharp cutoff), together with the known linear term $x\AN(1)$.
In the logarithmic variable $u=\log x$,
\[
  e^{-u/2}\DeltaN(e^u)=\sum_{1\le n<2N}(-1)^{n-1}w(n/N)\,n^{-1/2}\,E(u-\log n),
\]
a finite linear filter applied to $E$ at the lags $\log n\in[\log 2,\log 2N)$, whose transfer function at frequency $\gamma$ is $\AN(\tfrac12+i\gamma)$ (and $\ANsharp(\tfrac12+i\gamma)$ in the sharp case). This is why the spectral sums $\sum_\rho\abs{\AN(\rho)}^2/\abs{\rho}^2$ and $\sum_\rho\abs{\ANsharp(\rho)}^2/\abs{\rho}^2$ govern the prediction error.

\paragraph{Longer horizons via Dirichlet inversion.}
To predict $Y(\tau)$ for $0<\tau\le\log 2$, all lags $\log n-\tau$ ($n\ge2$) are nonnegative, so the truncated identity uses only the past $Y(\tau-\log n)\in\set{Y(-s):s\ge0}$.
When $\tau>\log 2$, the terms with $2\le n<e^\tau$ have $\tau-\log n>0$ and would peek into the future.
We eliminate them using the Dirichlet inverse $b$ of $\varepsilon(n)=(-1)^{n-1}$, characterised by $(b*\varepsilon)(n)=\sum_{m\mid n}b_m(-1)^{n/m-1}=\delta_{n,1}$ (with $b_1=1$).
Since $\sum_{m\ge1}b_m m^{-s}=\eta(s)^{-1}=(1-2^{1-s})^{-1}\zeta(s)^{-1}$, writing $m=2^a r$ with $a\ge0$ and $r$ odd yields the explicit formula
\[
  b_{2^a r}=\begin{cases}\mu_{\mathrm M}(r), & a=0,\\ 2^{a-1}\mu_{\mathrm M}(r), & a\ge1,\end{cases}
\]
where $\mu_{\mathrm M}$ is the M\"obius function.
For $\tau>0$, set
\begin{equation}\label{eq:Ktau}
  \Ktau\defeq\Bigl(\sum_{1\le m<e^\tau}\abs{b_m}\,m^{-1/2}\Bigr)\Bigl(\sum_{1\le m<e^\tau}\abs{b_m}\,m^{1/2}\Bigr),
  \qquad
  \Mtau\defeq\ceil{e^\tau}-1.
\end{equation}
Thus $\Mtau$ is the largest integer strictly smaller than $e^\tau$, $\Mtau=\Ktau=1$ for $0<\tau\le\log 2$, and from the explicit formula for $b_m$ one sees $\Ktau=O(e^{2\tau})$ as $\tau\to\infty$.
Given either $A_N$ or $A_N^\sharp$, the corrected Dirichlet polynomial $D_N(s)\defeq\sum_{1\le m<e^\tau}b_m m^{-s}A_{N/m}(s)$ vanishes identically on the forbidden indices $2\le n<e^\tau$, satisfies $D_N(s)=1+\sum_{e^\tau\le n<2N}c_n n^{-s}$ (or $e^\tau\le n\le N$ in the sharp case), and inherits the smallness of $A_{N/m}$ at the low zeros; it is used to prove \cref{thm:upper}.

%% file: sections/3_results.tex
\section{Results}
\label{sec:results}

Our upper bounds rest on two complementary facts about the truncated eta polynomials $\AN$ and $\ANsharp$: at zeros of height $\abs\gamma\le N$ they are small, and over the higher zeros $\abs\gamma>N$ their weighted mean square is bounded directly by contour integration.
Throughout this section we use the notation of \cref{sec:prelim} together with the classical zero-count estimate: there is an absolute constant $C_Z\ge1$ such that, counting zeros with multiplicity,
\begin{equation}\label{eq:zerocount}
  \#\set{\rho : T\le\gamma\le T+1} \le C_Z\log(2+\abs{T})
  \qquad\text{for every } T\in\R.
\end{equation}
This follows from the bound $N(T+1)-N(T)=O(\log T)$ for $T\ge T_0$ \citep[Theorem~9.2]{Titchmarsh1986} by covering $[T,T+1]$ with two half-open unit intervals and using the symmetry $\gamma\mapsto-\gamma$ together with the absence of zeros with $\abs\gamma<14$.

\subsection{Partial sums of \texorpdfstring{$\eta$}{eta} at the zeros}

We first record the behaviour of both the smoothed and sharp truncations on the critical line.

\begin{restatable}[Smoothed partial sums near the critical line]{lemma}{LemMellin}\label{lem:mellin}
For every integer $k\ge1$ there is a constant $C_k>0$, depending only on $k$ and $w$, such that for all real $N\ge1$ and all $t\in\R$,
\[
  \abs*{\AN(\tfrac12+it)-\eta(\tfrac12+it)} \le C_k\Bigl(\frac{1+\abs{t}}{N}\Bigr)^{k}.
\]
In particular, $\abs{\AN(\rho)}\le C_k\bigl((1+\abs{\gamma})/N\bigr)^k$ at every nontrivial zero $\rho=\tfrac12+i\gamma$ of $\zeta$.
\end{restatable}

\begin{proof}[Proof idea]
The Mellin transform of $w$ is $\tilde w(z)=F(z)/z$ with $F(z)\defeq-\int_1^2w'(y)y^z\rd y$ entire, so $\tilde w$ has a single simple pole at $z=0$ of residue $1$ and decays faster than any power on vertical lines.
Mellin inversion yields $\AN(s)=\frac1{2\pi i}\int_{(1)}\eta(s+z)N^z\tilde w(z)\rd z$.
Shifting the contour to $\re z=-k$ picks up the residue $\eta(s)$ at $z=0$ and leaves an integral carrying $N^{-k}$.
On $\re s=\tfrac12-k$, the functional equation and the reflection formula for $\Gamma$ yield the exact bound $\abs{\zeta(\tfrac12-k+iy)}\le 2\zeta(k+\tfrac12)(k/2\pi)^k(1+\abs y)^k$ without appealing to Stirling's formula.
Evaluating at $t=\gamma$, where $\eta(\rho)=0$, gives the second assertion. Full proof in \cref{sec:proof-mellin}.
\end{proof}

The sharp truncation $\ANsharp(s)=\sum_{n\le N}(-1)^{n-1}n^{-s}$ does not enjoy super-polynomial decay at low zeros, because the partial sums of a slowly oscillating alternating series miss their limit by roughly half the first omitted term.
Remarkably, it still achieves the optimal uniform bound $O(N^{-1/2})$ throughout $\abs t\le N$ by exact cancellation of the pole terms in the Hardy--Littlewood approximation to $\zeta(s)$.

\begin{restatable}[Sharp partial sums near the critical line]{lemma}{LemSharp}\label{lem:sharp}
There is an absolute constant $C_0>0$ such that for all real $N\ge1$ and all $t\in\R$ with $\abs t\le N$,
\[
  \abs*{\ANsharp(\tfrac12+it)-\eta(\tfrac12+it)} \le C_0\,N^{-1/2}.
\]
In particular, $\abs{\ANsharp(\rho)}\le C_0\,N^{-1/2}$ at every nontrivial zero $\rho=\tfrac12+i\gamma$ of $\zeta$ with $\abs\gamma\le N$.
\end{restatable}

\begin{proof}[Proof idea]
For $1\le N<2$ and $\abs t\le N$ the bound holds by compactness. For $N\ge2$, write $\ANsharp(s)=\sum_{n\le N}n^{-s}-2^{1-s}\sum_{m\le N/2}m^{-s}$ and apply the Hardy--Littlewood approximation $\zeta(s)=\sum_{n\le x}n^{-s}-x^{1-s}/(1-s)+O(x^{-\sigma})$ \citep[Theorem~4.11]{Titchmarsh1986} at $x=N$ and $x=N/2$ (both valid for $\abs t\le N<\tfrac\pi2 N$). The pole terms $N^{1-s}/(1-s)$ and $2^{1-s}(N/2)^{1-s}/(1-s)$ cancel identically, leaving $\ANsharp(s)=\eta(s)+O(N^{-1/2})$. Full proof in \cref{sec:proof-sharp}.
\end{proof}

Combining these low-zero estimates with contour integration over the high zeros gives our main mean-square bound, matching the naive density-times-mean-square count $(\log N)^2/N$ for both cutoffs.

\begin{restatable}[Mean square over the zeros]{proposition}{PropMeansq}\label{prop:meansq}
There are constants $C_w>0$ (depending only on $w$) and $C_{\sharp}>0$ (absolute) such that for all real $N\ge1$,
\[
  \sum_\rho \frac{\abs{\AN(\rho)}^2}{\abs{\rho}^2} \le C_w\,\frac{\log^2(2N)}{N}
  \qquad\text{and}\qquad
  \sum_\rho \frac{\abs{\ANsharp(\rho)}^2}{\abs{\rho}^2} \le C_{\sharp}\,\frac{\log^2(2N)}{N},
\]
the sums running over all nontrivial zeros of $\zeta$ with multiplicity.
\end{restatable}

\begin{proof}[Proof idea]
Split the zeros at height $N$.
For $\abs\gamma\le N$, \cref{lem:mellin} (with $k=1$) gives $O(\log(2N)/N)$ for $\AN$, while \cref{lem:sharp} gives $O(1/N)$ for $\ANsharp$.
For $\abs\gamma>N$, partition into dyadic shells $T_j<\abs\gamma\le 2T_j$ with $T_j=2^jN$ (noting that shells with $T_j<7$ are empty).
For any real-coefficient Dirichlet polynomial $A(s)=\sum_{n<2N}a_n n^{-s}$ with $\abs{a_n}\le1$ (covering both $\AN$ and $\ANsharp$), $\bar\rho=1-\rho$ gives $\abs{A(\rho)}^2=A(\rho)A(1-\rho)$, which is the residue of $(\zeta'/\zeta)(s)A(s)A(1-s)$ at $\rho$.
We integrate $(\zeta'/\zeta)(s)A(s)A(1-s)$ around a rectangle with vertical sides $\re s=1+\delta$ and $\re s=-\delta$, where $\delta=\frac1{2\log(2N)}$, and horizontal cuts $T_1\in[T_j/2,T_j)$ and $T_2\in(2T_j,5T_j/2]$ selected by averaging over the subset of heights staying $\gg 1/\log(2T_j)$ from all zeros.
By the functional equation $\frac{\zeta'}{\zeta}(1-s)=\frac{\chi'}{\chi}(1-s)-\frac{\zeta'}{\zeta}(s)$, the vertical sides split into two integrals:
\begin{enumerate}
  \item an integral of $-\frac{\chi'}{\chi}(1-s)A(s)A(1-s)$, which shifts back to $\re s=\tfrac12$ and is bounded by $O(T_j\log(2T_j)\log(2N))$ via the Montgomery--Vaughan mean value inequality \eqref{eq:MV};
  \item the real part of $\int (\zeta'/\zeta)(1+\delta+it)A(1+\delta+it)A(-\delta-it)\rd t$, which expands into an absolutely convergent Dirichlet series and integrates term by term to $O((T_j+N)\log^2(2N))$.
\end{enumerate}
The averaged horizontal cuts contribute only $O(\sqrt{N}\log^2(2T_j))$.
Thus $\sum_{T_j<\abs\gamma\le 2T_j}\abs{A(\rho)}^2\ll T_j\log(2T_j)\log(2N)$; dividing by $T_j^2$ and summing over $j\ge0$ gives $O(\log^2(2N)/N)$. Full proof in \cref{sec:proof-meansq}.
\end{proof}

\subsection{The Chebyshev predictor}

For $0<\tau\le\log 2$, the truncated Chebyshev identity uses only past lags $\log n-\tau\ge0$, and its mean-square error in $\Ltwo$ is directly the zero sum of \cref{prop:meansq}.
For $\tau>\log 2$, convolving with the truncated Dirichlet inverse $b$ of $\varepsilon(n)=(-1)^{n-1}$ removes the future terms $2\le n<e^\tau$ at the cost of the factor $\Ktau$ from \eqref{eq:Ktau}.

\begin{restatable}[Upper bound by explicit Chebyshev predictors]{theorem}{ThmUpper}\label{thm:upper}
Let $b$, $\Ktau$, $\Mtau=\ceil{e^\tau}-1$, $C_{\sharp}$, and $C_w$ be as in \eqref{eq:Ktau} and \cref{prop:meansq}.
\begin{enumerate}[label=(\roman*)]
  \item \emph{Sharp truncation (all $L\ge0$, $\tau>0$).} Set $N\defeq e^{L+\tau}$ and $c_n^{\sharp}\defeq\sum_{m\mid n,\,m<e^\tau}b_m(-1)^{n/m-1}$. Then the lags $\log n-\tau$ ($e^\tau\le n\le N$) lie in $[0,L]$, and
  \[
    \sigsq(L,\tau)
    \;\le\;\Bigl\|e_\tau+\sum_{e^\tau\le n\le N}c_n^{\sharp}\,n^{-1/2}\,e_{\tau-\log n}\Bigr\|_{\Ltwo}^2
    \;\le\;C_{\sharp}\Ktau\,(L+\tau+\log 2)^2\,e^{-(L+\tau)}.
  \]
  \item \emph{Smooth truncation ($e^{L+\tau}\ge 2\Mtau$).} Set $N\defeq \tfrac12 e^{L+\tau}$ and $c_n\defeq w(n/N)\sum_{m\mid n,\,m<e^\tau}b_m(-1)^{n/m-1}$. Then the lags $\log n-\tau$ ($e^\tau\le n<2N$) lie in $[0,L)$, and
  \[
    \sigsq(L,\tau)
    \;\le\;\Bigl\|e_\tau+\sum_{e^\tau\le n<2N}c_n\,n^{-1/2}\,e_{\tau-\log n}\Bigr\|_{\Ltwo}^2
    \;\le\;2C_w\Ktau\,(L+\tau)^2\,e^{-(L+\tau)}.
  \]
\end{enumerate}
In particular, when $0<\tau\le\log 2$, we have $\Mtau=\Ktau=1$ and the predictors reduce to the unmodified sharp and smooth truncations of Chebyshev's identity, with $c_n^{\sharp}=(-1)^{n-1}$ and $c_n=(-1)^{n-1}w(n/N)$.
\end{restatable}

\begin{proof}
We give a unified proof covering both cases. Let $\eta_{\mathrm{cut}}(y)$ denote either $\mathbf 1_{[0,1]}(y)$ (case~(i), with $N=e^{L+\tau}$) or $w(y)$ (case~(ii), with $N=\tfrac12 e^{L+\tau}$), and write $A_M^*(s)\defeq\sum_{n\ge1}\varepsilon(n)\eta_{\mathrm{cut}}(n/M)n^{-s}$ for the corresponding partial sum and $C_*$ for $C_{\sharp}$ or $C_w$.

\textbf{Step 0 ($\mu$ is finite).} By \eqref{eq:zerocount},
$\sum_\rho\abs{\rho}^{-2}\le\sum_{m\in\Z}C_Z\log(2+\abs m)/\bigl(\frac14+((\abs m-1)_+)^2\bigr)<\infty$,
so $\mu$ is a finite positive measure and $\int\abs f^2\rd\mu=\sum_\rho\abs{f(\gamma)}^2/\abs\rho^2$ for every bounded function $f$.

\textbf{Step 1 ($N/m\ge1$).} The integers $m$ with $1\le m<e^\tau$ are $1,\dots,\Mtau$ (with $\Mtau\ge1$ since $e^\tau>1$). In case~(i), $N=e^{L+\tau}\ge e^\tau>\Mtau$, so $N/m>1$; in case~(ii), the hypothesis $e^{L+\tau}\ge2\Mtau$ is equivalent to $N\ge\Mtau$, so $N/m\ge1$. Thus $A_{N/m}^*$ is defined and \cref{prop:meansq} applies to each $m$.

\textbf{Step 2 (Dirichlet coefficients).} Define
$D_N^*(s)\defeq\sum_{1\le m<e^\tau}b_m\,m^{-s}A_{N/m}^*(s)$.
Substituting $n=km$ gives $k/(N/m)=n/N$, so
\[
  D_N^*(s)=\sum_{n\ge1}c_n^*\,n^{-s},
  \qquad
  c_n^*\defeq\eta_{\mathrm{cut}}(n/N)\sum_{m\mid n,\ m<e^\tau}b_m\varepsilon(n/m).
\]
For $1\le n<e^\tau$, every divisor $m$ of $n$ satisfies $m\le n<e^\tau$, so the inner sum is the full convolution $(b*\varepsilon)(n)=\delta_{n,1}$. Since $N\ge1$, we have $\eta_{\mathrm{cut}}(1/N)=1$, hence $c_1^*=1$ and $c_n^*=0$ for $2\le n<e^\tau$. Moreover, $\eta_{\mathrm{cut}}(n/N)=0$ for $n>N$ in case~(i) and for $n\ge2N$ in case~(ii). Thus $D_N^*(s)=1+\sum_{e^\tau\le n\le N}c_n^{\sharp}n^{-s}$ in case~(i) and $D_N^*(s)=1+\sum_{e^\tau\le n<2N}c_n n^{-s}$ in case~(ii).

\textbf{Step 3 (identification of the prediction error).} At $s=\tfrac12+i\gamma$,
\[
  e_\tau(\gamma)\,D_N^*(\tfrac12+i\gamma)
  = e_\tau(\gamma)+\sum_{n}c_n^*\,n^{-1/2}\,e_{\tau-\log n}(\gamma),
\]
where each index $n$ satisfies $e^\tau\le n\le N=e^{L+\tau}$ in case~(i) (so $s_n\defeq\log n-\tau\in[0,L]$) and $e^\tau\le n<2N=e^{L+\tau}$ in case~(ii) (so $s_n\in[0,L)$). (If the sum is empty, take the admissible zero predictor.) Using $\abs{e_\tau}=1$ and Step~0,
\[
  \sigsq(L,\tau)
  \le \Bigl\|e_\tau+\sum_{n}c_n^*\,n^{-1/2}\,e_{\tau-\log n}\Bigr\|_{\Ltwo}^2
  =\int_\R\abs{D_N^*(\tfrac12+i\gamma)}^2\rd\mu(\gamma)
  =\sum_\rho\frac{\abs{D_N^*(\rho)}^2}{\abs\rho^2}.
\]

\textbf{Step 4 (Cauchy--Schwarz and \cref{prop:meansq}).} Since $\re\rho=\tfrac12$, $\abs{m^{-\rho}}=m^{-1/2}$. Setting $x_m\defeq\abs{b_m}m^{-1/2}$ and $y_m\defeq\abs{A_{N/m}^*(\rho)}$, Cauchy--Schwarz gives
\[
  \abs{D_N^*(\rho)}^2
  \le\Bigl(\sum_{m<e^\tau}x_m\Bigr)\Bigl(\sum_{m<e^\tau}x_m y_m^2\Bigr).
\]
Summing over $\rho$ with weight $\abs\rho^{-2}$, applying \cref{prop:meansq} at $N/m\ge1$, and using $\log(2N/m)\le\log(2N)$ yields
\[
  \sum_\rho\frac{\abs{D_N^*(\rho)}^2}{\abs\rho^2}
  \le\Bigl(\sum_{m<e^\tau}\abs{b_m}m^{-1/2}\Bigr)\Bigl(\sum_{m<e^\tau}\abs{b_m}m^{1/2}\Bigr)\,C_*\,\frac{\log^2(2N)}{N}
  =C_*\Ktau\,\frac{\log^2(2N)}{N}.
\]
Substituting $N=e^{L+\tau}$ in case~(i) and $N=\tfrac12 e^{L+\tau}$ in case~(ii) completes the proof; when $0<\tau\le\log2$, the only integer $m<e^\tau$ is $m=1$, giving $\Mtau=\Ktau=1$ and $D_N^*=A_N^*$.
\end{proof}

\subsection{Quantitative lower bound from zero gaps, and the model theorem}

Can any finite window predict $Y(\tau)$ with zero error?
Because $\mu$ is purely atomic, the infinite past determines the future ($\sigsq(L,\tau)\to0$ as $L\to\infty$), and for an atomic measure supported on a periodic lattice, even a finite window can predict exactly (\cref{rem:lattice}).
For the zeta zeros, the asymptotic shrinking of consecutive gaps prevents exact finite-window prediction---and yields an explicit quantitative lower bound governed directly by how fast those gaps shrink.

\begin{restatable}[Quantitative lower bound via zero gaps]{theorem}{ThmPositive}\label{thm:positive}
Fix $L\ge0$ and $\tau>0$, and put $L'\defeq L+2\tau+2$ and $\Delta\defeq 2\pi/L'$.
Suppose $T_*\ge1$ is such that every interval $[T,\,T+\Delta/5]$ with $T\ge T_*$ contains the ordinate of a nontrivial zero of $\zeta$, and set $n_0\defeq\ceil{T_*/\Delta+\tfrac1{10}}$. Then
\begin{equation}\label{eq:lower-general}
  \sigsq(L,\tau)\;\ge\;\frac{\tau L'}{20\,(2n_0+1)^2}\;>\;0.
\end{equation}
In particular:
\begin{enumerate}[label=(\roman*)]
  \item \emph{Unconditionally:} there is an absolute constant $c>0$ such that for all $L\ge0$ and $\tau>0$,
  \[
    \sigsq(L,\tau)\;\ge\;\tau\exp\bigl(-\exp\bigl(c(L+\tau+1)\bigr)\bigr).
  \]
  \item \emph{Under bounded average zero gaps:} if consecutive positive zero ordinates satisfy $\gamma_{n+1}-\gamma_n\le B/\log\gamma_n$ for all sufficiently large $n$, then there exist constants $c_1,c_2>0$ depending only on $B$ such that for all $L\ge0$ and $\tau>0$,
  \[
    \sigsq(L,\tau)\;\ge\;c_1\,\tau\,e^{-c_2(L+\tau)}.
  \]
\end{enumerate}
\end{restatable}

\begin{proof}[Proof idea]
Set $I=(-L-1,2\tau+1)$ (length $L'=L+2\tau+2$).
For each integer $n\ge n_0$, choose a zero ordinate $\lambda_n\in[n\Delta-\Delta/10,\,n\Delta+\Delta/10]$, and set $\lambda_{-n}=-\lambda_n$; leave the finitely many central lattice points $\kappa_n=n\Delta$ ($\abs n<n_0$) unperturbed, and put $\kappa_n=\lambda_n$ for $\abs n\ge n_0$.
Because $\abs{\kappa_n/\Delta-n}\le\tfrac1{10}<\tfrac14$ for \emph{every} $n\in\Z$, Kadec's $\tfrac14$ theorem gives an explicit, uniform Riesz basis of $L^2(I)$ with inverse operator norm at most $2$---requiring neither Paley--Wiener nor finite frequency replacement.

Partition $[\tau,2\tau]$ into $M\defeq 2n_0+1$ equal subintervals $J_1,\dots,J_M$, and consider step functions $g=\sum_{j=1}^M c_j\mathbf 1_{J_j}\in L^2(I)$ normalized by $\sum\abs{c_j}^2=1$.
Imposing the $2n_0$ linear conditions that kill the central Riesz coordinates $d_n(g)$ ($\abs n<n_0$) and the integration constant $\theta(g)=\sum_{\abs n\ge n_0}d_n(g)/(i\lambda_n)$ leaves a nontrivial solution $g=\sum_{\abs n\ge n_0}d_n E_{\lambda_n}$.
Integrating term by term yields an explicit $h_g\in\Ltwo$ with $\norm{h_g}^2\le 5\tau/(L'M)$ such that $\inner{e_t}{h_g}=\int_0^t g(u)\rd u$ on $I$, vanishing identically on $[-L,\tau]$.
On the other hand, some coefficient satisfies $\abs{c_{j_0}}\ge M^{-1/2}$, so at an endpoint $t_1\in(\tau,2\tau]$ of $J_{j_0}$ we have $\abs{\inner{e_{t_1}}{h_g}}\ge\frac12\abs{c_{j_0}}\tau/M\ge\tau/(2M^{3/2})$.
For any finite combination $p\in\spn\set{e_{-s}:s\in[0,L]}$, the unitary shift $e_{t_1-\tau}p$ has frequencies in $[-L,\tau]$, hence is orthogonal to $h_g$; Cauchy--Schwarz therefore yields $\norm{e_\tau-p}=\norm{e_{t_1}-e_{t_1-\tau}p}\ge\abs{\inner{e_{t_1}}{h_g}}/\norm{h_g}$, giving \eqref{eq:lower-general}.
Part~(i) follows from Littlewood's bound $S(T)=O(\log T/\log\log T)$ \citep[Theorem~14.13]{Titchmarsh1986}, which allows $T_*=\exp(\exp(c_0 L'))$, while part~(ii) allows $T_*=\exp(c_0' L')$. Full proof in \cref{sec:proof-positive}.
\end{proof}

\begin{remark}[Why zero density is essential]\label{rem:lattice}
For an atomic spectrum supported on a lattice $(2\pi/\ell)\Z$, exact prediction from a finite window \emph{is} possible: $e_t=e_{t-\ell}$ in $L^2(\nu)$, so once $L\ge\ell$ we have $e_\tau=e_{\tau-j\ell}$ for a lag in $[-L,0]$ and $\sigsq(L,\tau)=0$.
In \cref{thm:positive}, the obstruction to such periodicity is precisely the shrinking of gaps between consecutive zero ordinates.
\end{remark}

Combining \cref{thm:upper,thm:positive} yields our two-sided theorem for the stationary model.

\begin{restatable}[Two-sided quantitative bounds for the model problem]{theorem}{ThmModel}\label{thm:model}
There is an absolute constant $c>0$, and for every $\tau>0$ a constant $C_\tau>0$ (independent of $\tau$ for $0<\tau\le\log 2$), such that for all $L\ge1$,
\[
  \tau\exp\bigl(-\exp\bigl(c(L+\tau+1)\bigr)\bigr)
  \;\le\;\sigsq(L,\tau)
  \;\le\;C_\tau\,(L+\tau)^2e^{-(L+\tau)}.
\]
The upper bound is achieved explicitly by both the sharp and smooth truncated Chebyshev identities of \cref{thm:upper} (taking $C_\tau=3C_{\sharp}\Ktau$ for the sharp cutoff, or $C_\tau=2C_w\Ktau$ for the smooth cutoff).
\end{restatable}

\begin{proof}
The lower bound is \cref{thm:positive}(i).
For $L\ge1$, we have $L+\tau+\log 2\le (1+\log 2)(L+\tau)<\sqrt{3}(L+\tau)$, so \cref{thm:upper}(i) gives the upper bound with $C_\tau=3C_{\sharp}\Ktau$.
Likewise, $L\ge1$ implies $e^{L+\tau}\ge e^{1+\tau}>2e^\tau>2\Mtau$, so \cref{thm:upper}(ii) gives the same bound with $C_\tau=2C_w\Ktau$.
\end{proof}

In the variable $N\asymp e^{L+\tau}$, \cref{thm:model} proves an upper bound of order $(\log N)^2/N$, matching the naive density-times-mean-square count of \cref{sec:intro}; the computations of \cref{sec:numerics} indicate a further single-logarithm cancellation down to $(\log N)/N$.

\subsection{Back to the actual primes}

When passing from the stationary model to the actual Chebyshev function $\psi(x)$, each distinct zero $\rho$ of multiplicity $m_\rho$ contributes $m_\rho^2$ rather than $m_\rho$ to the logarithmic mean square.
Bounding $m_\rho\le C_Z\log(2+\abs\gamma)$ via \eqref{eq:zerocount} immediately transfers \cref{prop:meansq} to the multiplicity-weighted sum at the cost of one logarithm.

\begin{restatable}[Mean square with multiplicity weights]{proposition}{PropMeansqMult}\label{prop:meansqmult}
There are constants $C'_w>0$ (depending only on $w$) and $C'_{\sharp}>0$ (absolute) such that for all real $N\ge1$,
\[
  \sum_\rho m_\rho\,\frac{\abs{\AN(\rho)}^2}{\abs\rho^2}\le C'_w\,\frac{\log^3(2N)}{N}
  \qquad\text{and}\qquad
  \sum_\rho m_\rho\,\frac{\abs{\ANsharp(\rho)}^2}{\abs\rho^2}\le C'_{\sharp}\,\frac{\log^3(2N)}{N},
\]
the sums running over all nontrivial zeros of $\zeta$ with multiplicity (so a zero of multiplicity $m$ contributes $m^2\abs{\AN(\rho)}^2/\abs\rho^2$ in total).
\end{restatable}

\begin{remark}[Multiplicity refinement]\label{rem:multiplicity}
Because \cref{prop:meansq} already bounds $\sum_{T_j<\abs\gamma\le 2T_j}\abs{A(\rho)}^2\ll T_j\log(2T_j)\log(2N)$ with multiplicity, \cref{prop:meansqmult} requires only an upper bound on $\max_{\abs\gamma\le 2T_j} m_\rho$.
Using $m_\rho\le C_Z\log(2+\abs\gamma)$ from \eqref{eq:zerocount} gives $\log^3(2N)/N$; invoking Littlewood's bound $m_\rho=O(\log\abs\gamma/\log\log\abs\gamma)$ \citep[Theorem~14.13]{Titchmarsh1986} improves this immediately to $O\bigl(\log^3(2N)/(N\log\log(4N))\bigr)$.
\end{remark}

We can now state our main result for the actual Chebyshev function $\psi(x)$.

\begin{restatable}[The Chebyshev predictor for the actual primes]{theorem}{ThmActual}\label{thm:actual}
For every real $N\ge1$, let $\DeltaN(x)$ and $\DeltaNsharp(x)$ be the smooth and sharp Chebyshev predictor errors of \eqref{eq:DeltaN}--\eqref{eq:DeltaNsharp}, corresponding to the affine predictors in \eqref{eq:pred-decomp} on $[x/(2N),\,x/2]$ and $[x/N,\,x/2]$, respectively. Then the logarithmic mean square of $\DeltaN$ exists and satisfies
\begin{align*}
  \lim_{X\to\infty}\frac1{\log X}\int_1^X\abs{\DeltaN(x)}^2\,\frac{\rd x}{x^2}
  &=\sum_{\gamma\ \mathrm{distinct}}\frac{m_\gamma^2\,\abs{\AN(\frac12+i\gamma)}^2}{\frac14+\gamma^2}
  =\sum_\rho m_\rho\,\frac{\abs{\AN(\rho)}^2}{\abs\rho^2}
  \le C'_w\,\frac{\log^3(2N)}{N},
\end{align*}
and the exact same identity and bound hold for $\DeltaNsharp$ and $\ANsharp$ with the absolute constant $C'_{\sharp}$.
If all zeros of $\zeta$ are simple, the limit equals $\int_\R\abs{\AN(\tfrac12+i\gamma)}^2\rd\mu(\gamma)$ (respectively with $\ANsharp$) and the upper bound improves to $C_w\log^2(2N)/N$ (respectively $C_{\sharp}\log^2(2N)/N$).
By comparison, the trivial predictor $\psi(x)\approx x$ has logarithmic mean square
\[
  \lim_{X\to\infty}\frac1{\log X}\int_1^X\abs{\psi(x)-x}^2\,\frac{\rd x}{x^2}
  =\sum_\rho\frac{m_\rho}{\abs\rho^2}
  \ge 2+\gamma_E-\log(4\pi)=0.04619\ldots
\]
\end{restatable}

\begin{proof}[Proof idea]
The limit identity extends Cram\'er's mean value theorem to a finite linear combination of translates of $E(u)=e^{-u/2}(\psi(e^u)-e^u)$, of the type covered by \citet[Theorem~1.14]{AkbaryNgShahabi2014}.
Our self-contained proof in \cref{sec:proof-actual} sets $x=e^u$, applies the truncated explicit formula on each unit window $[k,k+1]$ at height $T_k=e^{k+1}$ to combine the translates into $-\sum_{\abs\gamma\le T_k}D_q(\rho)e^{i\gamma u}/\rho$ plus a square-summable remainder, and controls the tail $\abs\gamma\ge T_0$ uniformly in $k$ by a Fej\'er-kernel local mean value inequality over zeros.
Parseval on the remaining finite trigonometric polynomial and a Minkowski exchange of $U\to\infty$ with $T_0\to\infty$ establish the identity for any finite Dirichlet polynomial $D_q$; specialising to $D_q=\AN$, $\ANsharp$, and $1$ and invoking \cref{prop:meansqmult,prop:meansq} complete the proof.
\end{proof}

\begin{remark}[Asymptotic nature of the constants]\label{rem:actual}
The constants $C_w,C_{\sharp},C'_w,C'_{\sharp}$ are not made explicit here, so \cref{thm:actual} establishes an asymptotic decay rate as $N\to\infty$ (with $X\to\infty$ taken first for each fixed $N$) rather than a threshold $N_0$ beyond which the Chebyshev predictor beats the trivial one.
Numerically (\cref{tab:primes}), the crossover occurs already between $N=4$ and $N=16$.
\end{remark}

%% file: sections/4_numerics.tex
\section{Numerical evidence}
\label{sec:numerics}

To test the sharpness of our bounds and probe the optimal predictor beyond what is proved in \cref{sec:results}, we report a series of numerical computations using the first $138{,}069$ zeros of $\zeta$ and the primes up to $e^{17}\approx 2.4\times10^7$.
Throughout this section, ``smooth'' refers to the $C^\infty$ cutoff with $w=1$ on $[0,1]$, $w=0$ on $[2,\infty)$, and
\[
  w(y)=\frac{f(2-y)}{f(2-y)+f(y-1)} \qquad(1<y<2),
\]
where $f(t)=e^{-1/t}$ for $t>0$ and $f(t)=0$ otherwise; we compare it with the sharp cutoff $w=\mathbf 1_{[0,1]}$ and the piecewise-linear ramp on $[1,2]$.
We write
\[
  R_w(N)\defeq\sum_\rho\frac{\abs{\AN(\rho)}^2}{\abs{\rho}^2}=\int_\R\abs{\AN(\tfrac12+i\gamma)}^2\rd\mu(\gamma)
\]
for the model mean-square error of the truncated identity (with the analogous quantity $R_{\sharp}(N)$ for $\ANsharp$), which coincides with the asymptotic prime mean square in \cref{thm:actual} whenever all zeros are simple.

\paragraph{Verification of the covariance kernel.}
We evaluate $k(v)$ from the closed-form prime representation of \citet[Proposition~6.1]{MatsumotoSuzuki2024Mscrew} quoted in \cref{sec:prelim}, using primes sieved up to $e^{16.05}$, and compare it against the truncated zero sum \eqref{eq:kernel} over all $138{,}069$ zeros with $0<\gamma\le 10^5$ (\cref{fig:kernel}).
The maximum absolute discrepancy is $3.4\times10^{-5}$, occurring as $v\to0^+$, where it agrees to within $2\times10^{-10}$ with a smooth-density estimate of the omitted tail $\sum_{\abs\gamma>10^5}\abs{\rho}^{-2}$ and lies below a rigorous upper bound for that tail; for $v\ge0.1$ the difference stays below $2\times10^{-6}$.
The derivative jumps of \cref{rem:corners} at the prime-power lags $v=\log n$ ($n\le9$), computed from the closed form, match $\Lambda(n)/\sqrt n$ to seven significant digits.

\begin{figure}[htbp]
  \centering
  \includegraphics[width=0.74\linewidth]{figures/fig_kernel.png}
  \caption{The covariance kernel $k(v)$ of \eqref{eq:kernel} for $0<v\le6$. Top: the closed form in the primes \citep[Proposition~6.1]{MatsumotoSuzuki2024Mscrew} and the sum over the zeros with $\abs{\gamma}\le10^5$ coincide at plotting resolution; vertical grey lines mark the prime-power lags $v=\log n$ ($n\le32$), where $k'$ jumps by $\Lambda(n)/\sqrt n$ (\cref{rem:corners}). Bottom: the absolute difference between the two evaluations.}
  \label{fig:kernel}
\end{figure}

\paragraph{The true power of the logarithm.}
We compute $R_w(N)$ and $R_{\sharp}(N)$ via the quadratic form $\sum_{m,n}a_ma_n k(\log(m/n))$ with $a_n=(-1)^{n-1}w(n/N)n^{-1/2}$, using the closed-form kernel.
As an independent cross-check, evaluating the zero sum directly over the $138{,}069$ zeros plus a tail model above height $10^5$ agrees with the quadratic form to relative error $1.4\times10^{-6}$ across the range where the tail bracket is tight.
On the pre-specified fit window $64\le N\le16384$ (\cref{tab:logpower,fig:NR}), the smooth cutoff obeys an extraordinarily clean linear law in $\log N$:
\[
  N\,R_w(N)\;\approx\;0.0596+0.1580\,\log N \qquad(64\le N\le16384),
\]
with root-mean-square relative residual below $10^{-4}$; the held-out extension point $N=32768$ lies on the same line to four significant digits.
Fits with $\log^2 N$ or $\log^3 N$ are cleanly rejected: as seen in the last column of \cref{tab:logpower}, $NR_w(N)/\log^2(2N)$ decreases steadily like $(\log N)^{-1}$.
Allowing a free exponent on the logarithm gives $0.94$ (for $\log N$) or $1.05$ (for $\log 2N$), bracketing and drifting toward $1$.
The sharp cutoff displays the same single-logarithm scaling with a larger slope, $N R_{\sharp}(N)\approx -0.0058+0.2511\,\log N$, while the piecewise-linear ramp closely tracks the smooth cutoff.
Thus both cutoffs decay like $(\log N)/N$, one logarithm faster than the $\log^2(2N)/N$ bound of \cref{prop:meansq}.

Separating the zero sum at height $N$ directly confirms the spectral mechanism of \cref{lem:mellin,lem:sharp}:
\begin{itemize}
  \item For the \emph{smooth} cutoff ($N\ge512$), all zeros with $\abs\gamma\le N$ combined contribute only about $2\times10^{-14}$ to $R_w(N)$, so the entire error arises from $\abs\gamma>N$.
  \item For the \emph{sharp} cutoff, the low zeros $\abs\gamma\le N$ contribute roughly $\frac1{4N}\sum_{\abs\gamma\le N}\abs\rho^{-2}$ ($7.0\times10^{-7}$ at $N=16384$), and $2\sqrt N\abs{\ANsharp(\rho)}\in[0.9992,1.0006]$ across all $60$ zeros with $0<\gamma\le N/100$ at $N=16384$: half the first omitted term, matching the $O(N^{-1/2})$ scale of \cref{lem:sharp}.
\end{itemize}

\begin{table}[htbp]
  \centering
  \caption{Computed values of $N R_{\sharp}(N)$ (sharp cutoff), $N R_w(N)$ (smooth cutoff), and the ratio $N R_w(N)/\log^2(2N)$ against the bound of \cref{prop:meansq}, evaluated from the closed-form kernel. The final row ($N=32768$) is a held-out extension outside the fit window.}
  \label{tab:logpower}
  \begin{tabular}{rccc}
    \toprule
    $N$ & $N R_{\sharp}(N)$, sharp & $N R_w(N)$, smooth & $N R_w(N)/\log^2(2N)$, smooth \\
    \midrule
    64    & 1.0363 & 0.7166 & 0.03044 \\
    256   & 1.3874 & 0.9356 & 0.02404 \\
    1024  & 1.7356 & 1.1545 & 0.01986 \\
    4096  & 2.0827 & 1.3735 & 0.01692 \\
    16384 & 2.4295 & 1.5925 & 0.01473 \\
    \midrule
    32768 & 2.6028 & 1.7020 & 0.01384 \\
    \bottomrule
  \end{tabular}
\end{table}

\begin{figure}[htbp]
  \centering
  \includegraphics[width=0.74\linewidth]{figures/fig_NR_vs_N.png}
  \caption{$N R_w(N)$ versus $\log N$ for the sharp, smooth, and piecewise-linear cutoffs ($4\le N\le32768$). The dotted line is the linear fit $0.0596+0.1580\log N$ to the smooth cutoff on $64\le N\le16384$. All three curves grow linearly in $\log N$, showing a single power of the logarithm where \cref{prop:meansq} proves $\log^2(2N)/N$.}
  \label{fig:NR}
\end{figure}

\paragraph{The optimal predictor on log-integer lags.}
How close is Chebyshev's explicit predictor to the best possible linear predictor?
Computing $\sigsq(L,\tau)$ directly by discretising $[-L,0]$ on a uniform grid is numerically demanding, because resolving frequencies up to height $e^L$ requires grid spacing well below $e^{-L}$; uniform-grid approximations converged (to within $2\%$ per halving of the grid) only for $L\le2$, yielding $\sigsq(L,0.5)/k(0)=0.709,\,0.503,\,0.333,\,0.231$ at $L=0.5,1,1.5,2$.

To probe much larger windows, we restrict the predictor lags to the logarithms of integers. For $0<\tau\le\log 2$, the optimal predictor of $Y(\tau)$ using $Y(\tau-\log n)$ ($2\le n\le J$) has mean-square error
\[
  S(J)\defeq\min_{c_2,\dots,c_J\in\C}\int_\R\Bigl|1+\sum_{n=2}^J c_n\,n^{-i\gamma}\Bigr|^2\rd\mu(\gamma),
\]
which is independent of $\tau$ and satisfies $S(J)\ge\sigsq(\log J-\tau,\tau)$ because every lag lies in $[0,\log J-\tau]$.
We computed $S(J)$ for every $J\le8192$ via a single Cholesky factorisation of the Gram matrix $\bigl(k(\log(m/n))\bigr)_{1\le m,n\le J}$ (verified against $30$-digit arithmetic).
Fitting $S(J)\approx a J^{-c}\log J$ on dyadic $J\in[64,8192]$ gives $c=1.018\pm0.002$, stable across sub-windows, whereas models with no logarithm or with $\log^2 J$ drift systematically; a descriptive fit is
\[
  S(J)\;\approx\;\frac{0.0425+0.0541\,\log J}{J}.
\]
Thus the Chebyshev predictor achieves the \emph{exact same decay rate} as the optimal log-integer predictor, with a constant roughly $5$ times larger: the ratio $S(J)/R_w(J/2)$ decreases slowly from $0.221$ at $J=64$ to $0.193$ at $J=8192$ (\cref{fig:S}).
Where direct computation of $\sigsq$ converged ($L\le2$), $S$ exceeds $\sigsq$ by factors of $1.2$ to $1.4$.

Inspecting the optimal log-integer weights reveals an unexpected arithmetic structure (\cref{fig:coeff}).
Rather than alternating in sign like Chebyshev's weights, the normalised optimal coefficients $c_n\sqrt n$ are positive for $97\%$ of $n$ and track Euler's ratio $\varphi(n)/n$---the Dirichlet coefficients of $\zeta(s)/\zeta(s+1)$---with correlation $0.996$ for $n\le J/4$, followed by a sharp boundary layer near $n=J$.
Notably, $\zeta(s)/\zeta(s+1)$ also vanishes at every nontrivial zero of $\zeta$, just as $\eta(s)$ does; however, a naive truncation of $\zeta(s)/\zeta(s+1)$ performs poorly (its error grows for $N\ge512$), apparently because the pole at $s=1$ turns a hard cutoff into a large residual that the optimal predictor's boundary layer suppresses.

\begin{figure}[htbp]
  \centering
  \includegraphics[width=0.74\linewidth]{figures/fig_S_vs_M.png}
  \caption{Optimal log-integer prediction error $S(J)$ ($J\le8192$) compared with the smoothly truncated Chebyshev predictor (plotted at $J=2N$) and the sharp Chebyshev predictor (plotted at $J=N$), on log-log axes. The dotted curve is $(0.0425+0.0541\log J)/J$. All three decay like $(\log J)/J$, with $S(J)/R_w(J/2)\approx0.2$.}
  \label{fig:S}
\end{figure}

\begin{figure}[htbp]
  \centering
  \includegraphics[width=0.74\linewidth]{figures/fig_optimal_coefficients.png}
  \caption{Normalised optimal weights $c_n\sqrt n$ of the best log-integer predictor ($J=4096$) plotted alongside $\varphi(n)/n$ and the oscillating Chebyshev weights $(-1)^{n-1}w(2n/J)$. Away from a boundary layer near $n=J$, the optimal weights closely track $\varphi(n)/n$.}
  \label{fig:coeff}
\end{figure}

\paragraph{Tests on the actual primes.}
Finally, we sieved all primes up to $e^{17}\approx 2.4\times10^7$ and computed the empirical mean square of $e^{-u/2}\DeltaN(e^u)$ over the pre-specified window $u\in[\log 2N+8,\,17]$ for the smooth cutoff (\cref{tab:primes}).
Across $N=16,64,256,1024$, the ratio of the empirical prime mean square to the theoretical spectral prediction $R_w(N)$ lies within $1.3\%$ of $1$ (with the ratios on the two halves of each window lying in $[0.965,1.012]$); for the trivial predictor $\psi(x)\approx x$, the empirical mean square of $E(u)$ on $[8,17]$ is $0.975\,k(0)$.
Comparing the computed values of $R_w(N)$ against $k(0)=0.0462$, the smooth Chebyshev predictor is worse than the trivial baseline at $N=4$, beats it by $N=16$, and reduces the mean-square error by more than a factor of $40$ at $N=1024$.
Because the observation windows span only $1.4$ to $5.5$ units in $u$, these computations serve as a finite-scale check of \cref{thm:actual} rather than a direct measurement of the $X\to\infty$ limit.
Independently, Chebyshev's exact identity \eqref{eq:chebyshev} was verified to machine precision at $20$ test points $x\le10^6$.

\begin{table}[htbp]
  \centering
  \caption{Empirical test on the actual primes (sieved to $e^{17}$). Shown are the spectral prediction $R_w(N)=\sum_\rho\abs{\AN(\rho)}^2/\abs\rho^2$ (smooth cutoff; first row is the trivial predictor, $k(0)$) and the ratio of the empirical mean square of $e^{-u/2}\DeltaN(e^u)$ over $u\in[\log 2N+8,\,17]$ (respectively $E(u)$ over $[8,17]$) to $R_w(N)$. The dash at $N=4$ indicates that the empirical integral was not evaluated there. The spread between the two halves of each window is about $\pm3.5\%$.}
  \label{tab:primes}
  \begin{tabular}{rcc}
    \toprule
    $N$ & $R_w(N)$ & empirical / predicted \\
    \midrule
    trivial & 0.0462 & 0.975 \\
    4    & 0.0697 & -- \\
    16   & 0.0311 & 0.987 \\
    64   & 0.0112 & 0.988 \\
    256  & 0.00365 & 1.009 \\
    1024 & 0.00113 & 0.997 \\
    \bottomrule
  \end{tabular}
\end{table}

%% file: sections/5_discussion.tex
\section{Discussion and open problems}
\label{sec:discussion}

\Cref{thm:model} brackets the optimal prediction error in the stationary model between $\tau\exp\bigl(-\exp(c(L+\tau+1))\bigr)$ and $C_\tau(L+\tau)^2e^{-(L+\tau)}$, while \cref{thm:positive}(ii) shows that a bounded-average-gap hypothesis already sharpens the lower bound to a single exponential $c_1\tau e^{-c_2(L+\tau)}$.
The numerical evidence of \cref{sec:numerics} and the density heuristics of \cref{sec:intro} point to a much tighter common truth.

\begin{conjecture}\label{conj:rate}
For every fixed $\tau>0$ there exist constants $0<c_\tau\le c'_\tau$ such that for all $L\ge1$,
\[
  c_\tau\,L\,e^{-L}\;\le\;\sigsq(L,\tau)\;\le\;c'_\tau\,L\,e^{-L}.
\]
In particular, $\sigsq(L,\tau)=e^{-(1+o(1))L}$ as $L\to\infty$.
\end{conjecture}

\paragraph{Evidence and heuristic mechanism.}
On the upper side (for $0<\tau\le\log 2$), both the truncated Chebyshev predictors and the optimal log-integer predictor decay like $(\log N)/N$ (\cref{tab:logpower,fig:NR,fig:S}), which equals $Le^{-L}$ in terms of the window length $L=\log N+O(1)$.
On the lower side, Landau's density theorem \citep{Landau1967} suggests that a window of length $L$ cannot resolve frequencies above height of order $e^L$, whose spectral mass $\sum_{\abs\gamma>e^L}\abs\rho^{-2}$ is of order $Le^{-L}$.
Using the tail mass above height $2\pi e^L$ as a numerical proxy, the directly computed values of $\sigsq(L,0.5)$ for $L\le2$ lie between $0.50$ and $0.65$ times this proxy (and about $0.44$ at $\tau=1,L=2$).
Since $S(J)$ provides only an upper bound on $\sigsq$ and uniform-grid computations did not converge past $L=2$, the numerical support for the lower bound is naturally narrower than for the upper bound.

\paragraph{Why the remaining logarithmic factor resists on the upper side.}
Our contour-integration proof of \cref{prop:meansq} bounds the Dirichlet-series integral on $\re s=1+\delta$ by taking absolute values of the off-diagonal terms, which reaches $(\log N)^2/N$---matching the naive count---but cannot detect cancellation between the diagonal and prime-power off-diagonal terms.
To see the cancellation heuristically, recall Landau's explicit formula in Gonek's uniform form \citep{Gonek1993}: uniformly for $x,T>1$,
\begin{multline*}
  \sum_{0<\gamma\le T}x^\rho=-\frac{T}{2\pi}\Lambda(x)+O\bigl(x\log(2xT)\log\log(3x)\bigr)\\
  +O\Bigl(\log x\,\min\Bigl(T,\frac x{\langle x\rangle}\Bigr)\Bigr)+O\Bigl(\log(2T)\min\Bigl(T,\frac1{\log x}\Bigr)\Bigr),
\end{multline*}
where $\Lambda(x)=0$ unless $x$ is a prime power and $\langle x\rangle$ is the distance from $x$ to the nearest prime power other than $x$.
Expanding $\abs{\AN(\rho)}^2=\sum_{m,n}a_ma_n n^{-1}(n/m)^\rho$ over zeros at height $T\ge N$, the prime-power main term $-\frac{T}{2\pi}\Lambda(n/m)$ partially cancels the diagonal, heuristically reducing the mean of $\abs{\AN(\rho)}^2$ at height $T$ from $\log N$ to a constant times $\log N\cdot\log(T/N)/\log T$ (which smoothly vanishes as $T\to N^+$, matching \cref{lem:mellin}).
Integrating against the zero density $\frac1{2\pi}(\log T)\,T^{-2}\rd T$ over $T\ge N$ then yields $\log N\int_N^\infty\log(T/N)\,T^{-2}\rd T=(\log N)/N$.
Making this rigorous hits a classic barrier: the zeros that dominate the error have height $T\asymp N$, where the polynomial length $2N$ is comparable to $T$ and Gonek's error term $x\log(2xT)\log\log(3x)$ summed over $m,n<2N$ is of order $N\log N\log T\log\log N$, exceeding the conjectured main term $T\log N$ by a factor of $\log N\log\log N$.
Proving a single logarithm thus requires a mean value estimate over zeros for Dirichlet polynomials of length comparable to the height.

\paragraph{Why the sharp lower bound resists.}
\Cref{thm:positive} links the lower bound directly to maximal gaps between consecutive zeta zeros: the proof constructs a separating functional in $\Ltwo$ from a Kadec--Riesz subsequence above height $T_*$, where $T_*$ is the scale at which every interval of length $\Delta/5\asymp 1/L$ contains a zero ordinate.
Unconditionally, Littlewood's bound $S(T)=O(\log T/\log\log T)$ forces $T_*=\exp(\exp(cL))$, producing a doubly-exponential lower bound; even assuming that every gap is at most a bounded multiple of the average spacing $2\pi/\log\gamma$ yields $T_*=\exp(cL)$ and a single exponential $e^{-c_2 L}$ with a non-optimal constant $c_2$.
Closing this gap to $c_\tau Le^{-L}$ requires showing that every exponential sum $e^{i\tau\gamma}-\sum_j a_j e^{-is_j\gamma}$ with frequencies in $[-L,\tau]$ retains substantial weighted mass on the zeros at height $e^{(1+o(1))L}$---a sampling inequality that must operate right at the Landau density threshold without requiring uniform gap control at every height.

\paragraph{Open problems.}
We highlight three concrete problems suggested by our results and computations.
\begin{enumerate}[label=(\arabic*)]
  \item \emph{Closing the upper and lower gaps.}
    On the upper side, improve \cref{prop:meansq} from $O(\log^2(2N)/N)$ to $O((\log N)/N)$, or prove the sharp asymptotic $R_w(N)\sim c_w(\log N)/N$.
    On the lower side, improve \cref{thm:positive}(i) unconditionally from $\tau\exp(-\exp(c(L+\tau+1)))$ to a single-exponential bound $\sigsq(L,\tau)\ge e^{-C(L+\tau)}$, or to the conjectured rate $\sigsq(L,\tau)\ge e^{-(1+o(1))L}$ under a suitable zero-spacing or pair-correlation hypothesis.
  \item \emph{Structure of the optimal log-integer predictor.}
    Prove that $S(J)\sim c\,(\log J)/J$ as $J\to\infty$, and explain the empirical observation (\cref{fig:coeff}) that its normalised optimal weights $c_n\sqrt n$ closely track $\varphi(n)/n$---the coefficients of $\zeta(s)/\zeta(s+1)$---away from a boundary layer near $n=J$.
    Understanding this requires analysing the non-Toeplitz Gram matrix $\bigl(k(\log(m/n))\bigr)_{1\le m,n\le J}$ and the boundary-layer cancellation of the pole of $\zeta(s)/\zeta(s+1)$ at $s=1$.
  \item \emph{Learning the predictor from prime data.}
    Assume that all zeros of $\zeta$ are simple. Suppose one fits a linear predictor of $E(u+\tau)$ from $\set{E(u-s):s\in\mc S_U}$ by least squares over $u\in[0,U]$, where $\mc S_U\subset[0,L]$ is a finite lag set growing with $U$. Does the empirical risk converge to $\sigsq(L,\tau)$ as $U\to\infty$, and at what rate?
    Here the central obstacle is controlling the convergence rate of empirical autocovariances, which depends on lower bounds for differences $\abs{\gamma-\gamma'}$ between distinct zero ordinates.
\end{enumerate}

\paragraph{Conceptual perspectives and extensions.}
We close with two broader connections.
First, in the language of kernel methods and Gaussian processes, $k(v)$ is the covariance kernel of a stationary Gaussian process indexed by $\log x$, and $\sigsq(L,\tau)$ is its posterior (kriging) variance at $\tau$ given noiseless observations on $[-L,0]$---equivalently, the squared power function of the reproducing kernel Hilbert space of $k$.
The zeta zeros furnish an exact discrete Fourier-feature expansion $k(s-t)=\sum_\rho\abs{\rho}^{-2}e^{i\gamma s}\overline{e^{i\gamma t}}$, and Chebyshev's truncated identity acts as an explicit, non-adaptive interpolant supported on the centres $\tau-\log n$.

Second, on the spectral-theory side, \citet{Suzuki2026localWeil} associates to the zeta zeros a chain of de Branges spaces and a canonical system.
In Krein's prediction theory, finite-window prediction errors $\sigsq(L,\tau)$ are encoded in the Hamiltonian of the corresponding canonical system \citep{DymMcKean1976,Bingham2021prediction}, making it natural to seek a direct expression for $\sigsq(L,\tau)$ in terms of Suzuki's Hamiltonian.
Finally, the entire Chebyshev-predictor framework extends naturally to primes in arithmetic progressions via $\psi(x,\chi)$ for a non-principal Dirichlet character $\chi$ (using the generalised Riemann hypothesis for Dirichlet $L$-functions \citep{AlpogeLean2026}), with the truncated Dirichlet series $L(s,\chi)$ playing the role of $\eta(s)$---without even needing the alternating factor $(1-2^{1-s})$, since $L(s,\chi)$ is already entire.

%% file: sections/9_appendix.tex
\section{Proofs}
\label{sec:proofs}

This appendix contains the complete proofs of \cref{lem:mellin,lem:sharp},
\cref{prop:meansq,prop:meansqmult}, \cref{thm:positive}, and \cref{thm:actual};
the proofs of \cref{thm:upper,thm:model} appear in \cref{sec:results}.
Notation follows \cref{sec:prelim,sec:results}: $\rho=\tfrac12+i\gamma$ runs over
the nontrivial zeros of $\zeta$ counted with multiplicity, $m_\rho\ge1$ denotes
the multiplicity of $\rho$, $C_Z\ge1$ is the constant of \eqref{eq:zerocount},
and $\varepsilon(n)\defeq(-1)^{n-1}$. Each proof opens by listing the external
results it uses in the exact form invoked.

\input{sections/app_mellin}
\input{sections/app_meansq}
\input{sections/app_positive}
\input{sections/app_actual}

%% file: sections/app_mellin.tex
\subsection{Proof of \texorpdfstring{\cref{lem:mellin}}{the lemma on smoothed partial sums}}
\label{sec:proof-mellin}

\LemMellin*

\paragraph{External results.}
\begin{itemize}
\item[(E1a)] Functional equation: $\zeta(s)=2^s\pi^{s-1}\sin(\pi s/2)\Gamma(1-s)\zeta(1-s)$
  as meromorphic functions, for $s\ne0,1$ \citep[Theorem~2.1, eq.~(2.1.1)]{Titchmarsh1986}.
\item[(E1b)] For $\sigma>0$, $s\ne1$:
  $\zeta(s)=\frac{s}{s-1}-s\int_1^\infty\{x\}x^{-s-1}\rd x$, equivalent to
  \citet[eq.~(2.1.4)]{Titchmarsh1986}.
\item[(E1c)] Standard properties of $\Gamma$: $\Gamma(z+1)=z\Gamma(z)$,
  $\Gamma(z)\Gamma(1-z)=\pi/\sin(\pi z)$ (hence
  $\abs{\Gamma(\frac12+iy)}^2=\pi/\cosh(\pi y)$), $\Gamma(\bar z)=\overline{\Gamma(z)}$,
  and $\Gamma(z)=\int_0^\infty t^{z-1}e^{-t}\rd t$ for $\re z>0$; together with
  Fourier inversion for Schwartz functions.
\end{itemize}

\begin{proof}
Let $s=\frac12+it$ and fix an integer $k\ge1$.

\textbf{Step 1 ($\eta$ on $\re s>1$).} For $\re s>1$,
$\sum_{n\ge1}\varepsilon(n)n^{-s}=\sum n^{-s}-2\sum(2n)^{-s}=(1-2^{1-s})\zeta(s)=\eta(s)$
converges absolutely. The function $\eta$ is entire because $1-2^{1-s}$ cancels the simple pole of $\zeta$ at $s=1$.

\textbf{Step 2 (vanishing derivatives of $w$).} Since $w\in C^\infty([0,\infty))$ is constant on $[0,1]$ and on $[2,\infty)$, we have $w^{(j)}(1)=w^{(j)}(2)=0$ and $\supp w^{(j)}\subseteq[1,2]$ for all $j\ge1$.

\textbf{Step 3 (Mellin transform).} Define
$\tilde w(z)\defeq\int_0^\infty w(y)y^{z-1}\rd y$ for $\re z>0$.
Integrating by parts (boundary terms vanish at $0$ since $\re z>0$ and at $2$ since $w(2)=0$) gives $\tilde w(z)=F(z)/z$, where $F(z)\defeq-\int_1^2 w'(y)y^z\rd y$ is entire.
Thus $\tilde w$ extends meromorphically to $\C$ with a single simple pole at $z=0$ of residue $F(0)=-(w(2)-w(1))=1$.
Integrating by parts $j$ times (using Step~2) yields
\[
  (z+1)\cdots(z+j)F(z)=(-1)^{j+1}\int_1^2 w^{(j+1)}(y)y^{z+j}\rd y
\]
for all $z\in\C$ by analytic continuation. On $\re z=x$, the right-hand side is at most $\norm{w^{(j+1)}}_\infty 2^{\abs x+j}$, while $\abs{(z+1)\cdots(z+j)}\ge\abs{\im z}^j$. Hence for every $j\ge0$ and compact $[a,b]$ there is $B=B(j,a,b,w)$ such that $\abs{F(x+iv)}\le B(1+\abs v)^{-j}$ for all $x\in[a,b]$ and $v\in\R$. In particular, $\tilde w$ decays faster than any power on vertical lines, uniformly in vertical strips away from $z=0$.

\textbf{Step 4 (Mellin inversion).} Fix $c>0$ and put $g(u)\defeq w(e^u)e^{cu}$. Then $g(u)=e^{cu}$ on $u\le0$ and $g(u)=0$ on $u\ge\log 2$, so $g$ is a Schwartz function with Fourier transform $\int_\R g(u)e^{ivu}\rd u=\tilde w(c+iv)$. Fourier inversion rewritten with $y=e^u$ gives
\[
  w(y)=\frac1{2\pi i}\int_{(c)}\tilde w(z)y^{-z}\rd z\qquad(y>0),
\]
converging absolutely by Step~3.

\textbf{Step 5 (integral representation of $\AN$).} Take $c=1$ and $\re s=\frac12$. By Step~4, for every $n\ge1$,
\[
  \varepsilon(n)n^{-s}w(n/N)=\frac1{2\pi i}\int_{(1)}\varepsilon(n)n^{-s-z}N^z\tilde w(z)\rd z.
\]
Since $\sum_{n\ge1}\int_{(1)}\abs{n^{-s-z}N^z\tilde w(z)}\abs{\rd z}=N\zeta(3/2)\int_\R\abs{\tilde w(1+iv)}\rd v<\infty$, Tonelli's theorem permits summing over $n$ inside the integral. By Step~1 (as $\re(s+z)=3/2$),
\[
  \AN(s)=\frac1{2\pi i}\int_{(1)}\eta(s+z)N^z\tilde w(z)\rd z.
\]

\textbf{Step 6 (polynomial growth in the strip).} We check that $\abs{\eta(\sigma+iu)}\le C(1+\abs u)^A$ for $\frac12-k\le\sigma\le\frac32$ and $\abs u\ge1$, with $C,A$ depending only on $k$.
The factor $1-2^{1-s}$ satisfies $\abs{1-2^{1-s}}\le 1+2^{1/2+k}$.
For $\sigma\ge\frac12$ and $\abs u\ge1$, (E1b) gives $\abs{\zeta(\sigma+iu)}\le 3\abs{\sigma+iu}$.
For $\frac12-k\le\sigma<\frac12$, (E1a) gives $\zeta(s)=\chi(s)\zeta(1-s)$ with $\re(1-s)\in(\frac12,k+\frac12]$, so $\abs{\zeta(1-s)}\le 3(k+1)(1+\abs u)$ and $\abs{\chi(s)}\le 2^\sigma\pi^{\sigma-1}e^{\pi\abs u/2}\abs{\Gamma(1-s)}$.
To bound $\Gamma(x+iu)$ for $x>0$ and $u\in\R$, rotate the contour in $\Gamma(z)=\int_0^\infty t^{z-1}e^{-t}\rd t$ to the ray $\arg t=\phi\defeq\sign(u)(\pi/2-\delta)$ with $\delta\defeq 1/(1+\abs u)$: the circular arcs at $\abs t=R\to\infty$ and $\abs t=r\to0$ vanish, and on the ray we obtain
\[
  \abs{\Gamma(x+iu)}\le e^{-\abs u(\pi/2-\delta)}\Gamma(x)(\sin\delta)^{-x}
  \le e\,\Gamma(x)\bigl(\tfrac\pi2(1+\abs u)\bigr)^x e^{-\pi\abs u/2},
\]
using $\sin\delta\ge 2\delta/\pi$ and $e^{\delta\abs u}\le e$. Thus the bound holds with $A=k+\frac32$.

\textbf{Step 7 (contour shift).} The integrand $H(z)\defeq\eta(s+z)N^z\tilde w(z)$ is meromorphic with a single simple pole at $z=0$ of residue $\eta(s)$. Apply the residue theorem on the rectangle with corners $1\pm iY$, $-k\pm iY$. For $Y>\abs t+1$, Step~6 and Step~3 (with $j=k+4\ge A+2$) show that the horizontal sides are $O_{s,N}(Y^{-2})\to0$ as $Y\to\infty$. Since the vertical integral on $\re z=-k$ converges absolutely (Step~8),
\[
  \AN(s)-\eta(s)=\frac1{2\pi i}\int_{(-k)}\eta(s+z)N^z\tilde w(z)\rd z.
\]

\textbf{Step 8 (exact bound on $\re s=\frac12-k$).} Let $u_0=\frac12-k+iy$ ($y\in\R$). By (E1a),
$\zeta(u_0)=2^{u_0}\pi^{u_0-1}\sin(\pi u_0/2)\Gamma(1-u_0)\zeta(1-u_0)$.
We have $\abs{\zeta(1-u_0)}\le\zeta(k+\frac12)$ and $\abs{\sin(\pi u_0/2)}\le\cosh(\pi y/2)$.
By (E1c), $\Gamma(\frac12+k-iy)=\Gamma(\frac12-iy)\prod_{j=0}^{k-1}(\frac12+j-iy)$, with $\abs{\Gamma(\frac12-iy)}=\sqrt{\pi/\cosh(\pi y)}\le\sqrt{2\pi}\,e^{-\pi\abs y/2}$ and $\prod_{j=0}^{k-1}\abs{\frac12+j-iy}\le (k+\abs y)^k\le k^k(1+\abs y)^k$.
Using $\cosh(\pi y/2)e^{-\pi\abs y/2}\le1$ gives
\[
  \abs{\zeta(\tfrac12-k+iy)}\le 2\zeta(k+\tfrac12)\Bigl(\frac{k}{2\pi}\Bigr)^k(1+\abs y)^k,
\]
and hence $\abs{\eta(\frac12-k+iy)}\le E_k(1+\abs y)^k$ for all $y\in\R$, with $E_k\defeq 2(1+2^{1/2+k})\zeta(k+\frac12)(k/2\pi)^k$.

\textbf{Step 9 (conclusion).} On $z=-k+iv$ we have $\abs{N^z}=N^{-k}$ and $1+\abs{t+v}\le(1+\abs t)(1+\abs v)$. By Steps~7 and~8,
\[
  \abs{\AN(\tfrac12+it)-\eta(\tfrac12+it)}
  \le \frac{E_k}{2\pi}\Bigl(\frac{1+\abs t}{N}\Bigr)^k\int_\R(1+\abs v)^k\abs{\tilde w(-k+iv)}\rd v.
\]
The integral is finite by Step~3 (with $j=k+2$), yielding the first claim with $C_k\defeq(2\pi)^{-1}E_k\int_\R(1+\abs v)^k\abs{\tilde w(-k+iv)}\rd v$. Setting $t=\gamma$ at a critical-line zero $\rho=\frac12+i\gamma$, where $\eta(\rho)=0$, gives the second claim.
\end{proof}

\subsection{Proof of \texorpdfstring{\cref{lem:sharp}}{the lemma on sharp partial sums}}
\label{sec:proof-sharp}

\LemSharp*

\paragraph{External result.}
\begin{itemize}
\item[(E1d)] Hardy--Littlewood approximation to $\zeta(s)$ \citep[Theorem~4.11]{Titchmarsh1986}: for fixed $\sigma_0>0$ and $C>1$, uniformly for $\sigma\ge\sigma_0$, $x\ge1$, and $\abs t\le 2\pi x/C$,
  \[
    \zeta(\sigma+it)=\sum_{1\le n\le x}n^{-\sigma-it}-\frac{x^{1-\sigma-it}}{1-\sigma-it}+O_{\sigma_0,C}(x^{-\sigma}).
  \]
  We apply this with $\sigma_0=\frac12$ and $C=2$, so the valid range is $\abs t\le\pi x$.
\end{itemize}

\begin{proof}
Write $s=\frac12+it$ with $\abs t\le N$.

\textbf{Case $1\le N<2$.} Here $\ANsharp(s)=1$ and $\abs t<2$. Since $\eta$ is entire, $M_0\defeq\max_{\abs t\le2}\abs{1-\eta(\frac12+it)}<\infty$. As $N^{-1/2}>2^{-1/2}$, we have $\abs{\ANsharp(s)-\eta(s)}\le \sqrt2\,M_0 N^{-1/2}$.

\textbf{Case $N\ge2$.} Splitting $\ANsharp(s)$ into odd and even indices gives the identity
\[
  \ANsharp(s)=\sum_{1\le n\le N}n^{-s}-2^{1-s}\sum_{1\le m\le N/2}m^{-s}.
\]
Both $x=N$ and $x=N/2$ satisfy $x\ge1$ and $\abs t\le N<\frac\pi2 N=\pi(N/2)<\pi N$, so (E1d) applies at both $x=N$ and $x=N/2$ with an absolute implied constant $B_0$:
\begin{align*}
  \sum_{1\le n\le N}n^{-s} &= \zeta(s)+\frac{N^{1-s}}{1-s}+O(N^{-1/2}),\\
  \sum_{1\le m\le N/2}m^{-s} &= \zeta(s)+\frac{(N/2)^{1-s}}{1-s}+O\bigl((N/2)^{-1/2}\bigr).
\end{align*}
Multiplying the second relation by $2^{1-s}$ (which has modulus $\abs{2^{1-s}}=2^{1/2}$ on $\re s=\frac12$) and subtracting from the first, the pole terms cancel identically:
\[
  \frac{N^{1-s}}{1-s}-2^{1-s}\frac{(N/2)^{1-s}}{1-s}=\frac{N^{1-s}-N^{1-s}}{1-s}=0.
\]
Hence
\[
  \ANsharp(s)=(1-2^{1-s})\zeta(s)+O(N^{-1/2})=\eta(s)+O(N^{-1/2})
\]
uniformly for $N\ge2$ and $\abs t\le N$. Taking $C_0\defeq\max(\sqrt2\,M_0, 3B_0)$ covers all $N\ge1$, and setting $t=\gamma$ at a critical-line zero $\rho=\frac12+i\gamma$ with $\abs\gamma\le N$ (where $\eta(\rho)=0$) yields $\abs{\ANsharp(\rho)}\le C_0 N^{-1/2}$.
\end{proof}

%% file: sections/app_meansq.tex
\subsection{Proof of \texorpdfstring{\cref{prop:meansq}}{the mean-square proposition}}
\label{sec:proof-meansq}

\PropMeansq*

\paragraph{External results.}
\begin{itemize}
\item[(E2)] The zero count \eqref{eq:zerocount} with $C_Z\ge1$, from \citet[Theorem~9.2]{Titchmarsh1986}.
\item[(E3)] \citet[Corollary~3]{MontgomeryVaughan1974}: there is an absolute constant $C_{MV}>0$ such that for all real $X_0$, $X>0$, $M\ge1$, and complex $a_n$,
  \begin{equation}\label{eq:MV}
    \int_{X_0}^{X_0+X}\Bigl|\sum_{1\le n\le M}a_n n^{-it}\Bigr|^2\rd t
    \le (X+C_{MV}M)\sum_{1\le n\le M}\abs{a_n}^2.
  \end{equation}
\item[(E5)] Partial-fraction approximation to $\zeta'/\zeta$ \citep[Theorem~9.6(A)]{Titchmarsh1986}: uniformly for $-1\le\sigma\le 2$ and $t\ge2$ (away from zeros),
  \[
    \frac{\zeta'}{\zeta}(\sigma+it)=\sum_{\abs{\gamma-t}\le1}\frac{1}{\sigma+it-\rho}+O(\log t).
  \]
\item[(E6)] Logarithmic derivative of the functional equation \citep[eq.~(4.12.3)]{Titchmarsh1986}: with $\zeta(s)=\chi(s)\zeta(1-s)$,
  \[
    \frac{\zeta'}{\zeta}(1-s)=\frac{\chi'}{\chi}(1-s)-\frac{\zeta'}{\zeta}(s),
    \qquad
    \frac{\chi'}{\chi}(1-\sigma-it)=-\log\frac{t}{2\pi}+O\Bigl(\frac1t\Bigr)
  \]
  uniformly for $-1\le\sigma\le 2$ and $t\ge2$. Moreover $\chi(1-s)=\pi^{1/2-s}\Gamma(s/2)/\Gamma((1-s)/2)$ is holomorphic and nonvanishing on $\im s>0$.
\end{itemize}
We also use \cref{lem:mellin} (with $k=1$) and \cref{lem:sharp}.

The heart of both \cref{prop:meansq} and \cref{prop:meansqmult} is the following dyadic-shell estimate, which applies to any real-coefficient Dirichlet polynomial of length $<2N$ with bounded coefficients (covering both $\AN$ and $\ANsharp$).

\begin{lemma}[Dyadic-shell mean square over zeros]\label{lem:shell}
There is an absolute constant $C_{\mathrm{shell}}>0$ such that for every real $N\ge1$, every real $T\ge\max(N,7)$, and every Dirichlet polynomial $A(s)=\sum_{1\le n<2N}a_n n^{-s}$ with real coefficients satisfying $\abs{a_n}\le1$,
\[
  \sum_{T<\gamma\le 2T}\abs{A(\rho)}^2\le C_{\mathrm{shell}}\,T\log(2T)\log(2N),
\]
the sum running over nontrivial zeros $\rho=\tfrac12+i\gamma$ with multiplicity.
\end{lemma}

\begin{proof}
Throughout the proof, all implied constants in $\ll$ are absolute. Fix $N\ge1$ and $T\ge\max(N,7)$, and set
\[
  \delta\defeq\frac{1}{2\log(2N)}\in\Bigl(0,\,\frac{1}{2\log 2}\Bigr]\subset(0,1),
  \qquad
  c\defeq 1+\delta\in(1,2),
\]
so that $[1-c,c]=[-\delta,1+\delta]\subset[-1,2]$ and $n^{2\delta}\le(2N)^{1/\log(2N)}=e$ for all $1\le n<2N$.

\textbf{Step 1 (choosing well-separated horizontal cuts).}
Consider the intervals $I_1\defeq[T/2,T)$ and $I_2\defeq(2T,5T/2]$, each of length $T/2$.
Because $T\ge7$, we have $T/2\ge3.5>2$, and each enlarged interval $[T/2-1,T+1]$ and $[2T-1,5T/2+1]$ has length $T/2+2\le T-1.5$, so each is covered by at most $T$ closed unit intervals whose left endpoints lie in $[0,3T]$.
By \eqref{eq:zerocount}, each enlarged interval contains at most $T\cdot C_Z\log(2+3T)$ zero ordinates (with multiplicity).
Put
\[
  \eta\defeq\frac{1}{8C_Z\log(2+3T)}<1.
\]
Removing the open interval $(\gamma-\eta,\gamma+\eta)$ around every zero ordinate $\gamma$ removes total Lebesgue measure at most $T C_Z\log(2+3T)\cdot 2\eta=T/4$ from $I_1$, and similarly at most $T/4$ from $I_2$.
Hence the remaining good sets $G_1\subset I_1$ and $G_2\subset I_2$ satisfy $\abs{G_1}\ge T/4$ and $\abs{G_2}\ge T/4$, and every $t\in G_1\cup G_2$ satisfies $\abs{t-\gamma}\ge\eta$ for all zero ordinates $\gamma$.
By (E5) and \eqref{eq:zerocount}, for every $t\in G_1\cup G_2$ and every $\sigma\in[-\delta,1+\delta]\subset[-1,2]$,
\begin{equation}\label{eq:logderiv-horiz}
  \Bigl|\frac{\zeta'}{\zeta}(\sigma+it)\Bigr|
  \le \frac{2C_Z\log(2+3T)}{\eta}+O(\log T)
  \ll \log^2(2T).
\end{equation}

We now average the horizontal envelope $\Phi(t)\defeq\int_{-\delta}^{1+\delta}\abs{A(\sigma+it)}\abs{A(1-\sigma-it)}\rd\sigma$ over $G_1$.
By Tonelli's theorem and Cauchy--Schwarz in $t$,
\[
  \frac{1}{\abs{G_1}}\int_{G_1}\Phi(t)\rd t
  \le \frac{4}{T}\int_{-\delta}^{1+\delta}
  \Bigl(\int_{T/2}^T\abs{A(\sigma+it)}^2\rd t\Bigr)^{1/2}
  \Bigl(\int_{T/2}^T\abs{A(1-\sigma-it)}^2\rd t\Bigr)^{1/2}\rd\sigma.
\]
For any $\sigma\in[-\delta,1+\delta]$, \eqref{eq:MV} with $M=2N$ and $\abs{a_n}\le1$ yields
\[
  \int_{T/2}^T\abs{A(\sigma+it)}^2\rd t
  \le \Bigl(\frac T2+2C_{MV}N\Bigr)\sum_{1\le n<2N}n^{-2\sigma}.
\]
If $\sigma\ge\frac12$, then $\sum_{n<2N}n^{-2\sigma}\le\sum_{n<2N}n^{-1}\le 1+\log(2N)$; if $\sigma<\frac12$, then $n^{-2\sigma}=n^{-1}n^{1-2\sigma}\le n^{-1}(2N)^{1-2\sigma}$, so $\sum_{n<2N}n^{-2\sigma}\le(2N)^{1-2\sigma}(1+\log(2N))$.
In both cases $\sum_{n<2N}n^{-2\sigma}\le(2N)^{\max(0,1-2\sigma)}(1+\log(2N))$.
Applying the same bound at $1-\sigma$ and multiplying square roots (noting $\max(0,1-2\sigma)+\max(0,2\sigma-1)=2\abs{\sigma-\frac12}$) gives, since $T\ge N$,
\[
  \frac{1}{\abs{G_1}}\int_{G_1}\Phi(t)\rd t
  \ll (1+\log(2N))\int_{-\delta}^{1+\delta}(2N)^{\abs{\sigma-1/2}}\rd\sigma
  = 2(1+\log(2N))\frac{(2N)^{1/2+\delta}-1}{\log(2N)}
  \ll \sqrt{N},
\]
using $(2N)^\delta=e^{1/2}$ and $(1+\log(2N))/\log(2N)\le 1+1/\log 2$.
Therefore there exists $T_1\in G_1\subset[T/2,T)$ with $\Phi(T_1)\ll\sqrt{N}$.
By the identical argument on $G_2\subset(2T,5T/2]$, there exists $T_2\in G_2$ with $\Phi(T_2)\ll\sqrt{N}$.

\textbf{Step 2 (residue theorem and functional equation).}
Let $\mc R$ be the positively oriented rectangle with vertices $c+iT_1$, $c+iT_2$, $1-c+iT_2$, $1-c+iT_1$, and set
\[
  H(s)\defeq\frac{\zeta'}{\zeta}(s)\,A(s)\,A(1-s).
\]
Since $T_1\ge3.5>0$, $\mc R$ avoids $s=1$ and all trivial zeros, and contains no zeros on its boundary because $T_1,T_2\in G_1\cup G_2$.
Every nontrivial zero $\rho=\frac12+i\gamma$ lies on $\re s=\frac12\in(1-c,c)$ and satisfies $1-\rho=\bar\rho$.
Since $A$ has real coefficients, $A(\bar z)=\overline{A(z)}$, so $A(\rho)A(1-\rho)=\abs{A(\rho)}^2\ge0$.
At a zero $\rho$ of multiplicity $m_\rho$, $\zeta'/\zeta$ has a simple pole of residue $m_\rho$, and $A(s)A(1-s)$ is entire.
By the residue theorem and $T_1<T<2T<T_2$,
\begin{equation}\label{eq:rect-split}
  \sum_{T<\gamma\le 2T}\abs{A(\rho)}^2
  \le \sum_{T_1<\gamma<T_2}\abs{A(\rho)}^2
  = \frac{1}{2\pi i}\oint_{\mc R}H(s)\rd s
  = I_R+I_L+I_{\mathrm{top}}+I_{\mathrm{bot}},
\end{equation}
where $I_R,I_L,I_{\mathrm{top}},I_{\mathrm{bot}}$ denote the right, left, top, and bottom sides of $\mc R$.

By \eqref{eq:logderiv-horiz} and Step~1, the horizontal sides satisfy
\[
  \abs{I_{\mathrm{top}}}+\abs{I_{\mathrm{bot}}}
  \ll \log^2(2T)\bigl(\Phi(T_1)+\Phi(T_2)\bigr)
  \ll \sqrt{N}\log^2(2T).
\]
For the vertical sides, parameterise the right side by $s=c+it$ ($t\in[T_1,T_2]$, $\rd s=i\rd t$) and the left side by $w=1-c+it=1-\bar s$ going downward ($\rd w=-i\rd t$). Using $\zeta(\bar z)=\overline{\zeta(z)}$, $A(\bar z)=\overline{A(z)}$, and (E6),
\begin{align*}
  I_L &= -\frac{1}{2\pi}\int_{T_1}^{T_2}\overline{\frac{\zeta'}{\zeta}(1-s)\,A(1-s)\,A(s)}\,\rd t\\
  &= -\frac{1}{2\pi}\int_{T_1}^{T_2}\overline{\frac{\chi'}{\chi}(1-s)\,A(s)\,A(1-s)}\,\rd t
     +\frac{1}{2\pi}\int_{T_1}^{T_2}\overline{H(s)}\,\rd t.
\end{align*}
Adding $I_R=\frac{1}{2\pi}\int_{T_1}^{T_2}H(s)\rd t$ gives
\[
  I_R+I_L = \overline{J_1}+J_2,
\]
where
\begin{align*}
  J_1 &\defeq \frac{1}{2\pi}\int_{T_1}^{T_2}\Bigl(-\frac{\chi'}{\chi}(1-c-it)\Bigr)A(c+it)A(1-c-it)\rd t,\\
  J_2 &\defeq \frac{1}{\pi}\re\int_{T_1}^{T_2}\frac{\zeta'}{\zeta}(c+it)\,A(c+it)\,A(1-c-it)\rd t.
\end{align*}

\textbf{Step 3 (bounding $J_1$ by shifting to $\re s=\frac12$).}
By (E6), the function $s\mapsto-\frac{\chi'}{\chi}(1-s)A(s)A(1-s)$ is holomorphic on the rectangle $\frac12\le\re s\le c$, $T_1\le\im s\le T_2$.
By Cauchy's theorem,
\[
  J_1 = \frac{1}{2\pi}\int_{T_1}^{T_2}\Bigl(-\frac{\chi'}{\chi}(\tfrac12-it)\Bigr)\abs{A(\tfrac12+it)}^2\rd t + E_{\mathrm{top}}-E_{\mathrm{bot}},
\]
where $E_{\mathrm{top}},E_{\mathrm{bot}}$ are the horizontal segments $\sigma\in[\frac12,c]$ at $t=T_2,T_1$.
By (E6), $\abs{\frac{\chi'}{\chi}(1-\sigma-it)}\ll\log(2T)$ uniformly on $\sigma\in[\frac12,c]$ and $t\in[T_1,T_2]$.
Hence $\abs{E_{\mathrm{top}}}+\abs{E_{\mathrm{bot}}}\ll\log(2T)(\Phi(T_1)+\Phi(T_2))\ll\sqrt{N}\log(2T)$, while \eqref{eq:MV} on $[T_1,T_2]$ (length $T_2-T_1\le 2T$) gives
\[
  \int_{T_1}^{T_2}\abs{A(\tfrac12+it)}^2\rd t
  \le (2T+2C_{MV}N)\sum_{1\le n<2N}\frac{1}{n}
  \ll T\log(2N).
\]
Consequently, $\abs{J_1}\ll T\log(2T)\log(2N)+\sqrt{N}\log(2T)$.

\textbf{Step 4 (bounding $J_2$ on $\re s=1+\delta$).}
Since $c=1+\delta>1$, the Dirichlet series $-\frac{\zeta'}{\zeta}(s)=\sum_{m\ge1}\Lambda(m)m^{-s}$ converges absolutely and uniformly on $\re s=c$.
Multiplying by the finite sum $A(s)=\sum_{1\le d<2N}a_d d^{-s}$ gives
\[
  -\frac{\zeta'}{\zeta}(c+it)A(c+it)=\sum_{k=1}^\infty b_k k^{-c-it},
  \qquad b_k\defeq\sum_{\substack{d\mid k\\ d<2N}}a_d\Lambda(k/d),
\]
where $\abs{b_k}\le\sum_{d\mid k}\Lambda(k/d)=\log k$.
Multiplying by $A(1-c-it)=\sum_{1\le n<2N}a_n n^{\delta+it}$ and integrating term by term over $[T_1,T_2]$ (justified by uniform convergence) yields
\begin{align*}
  -\int_{T_1}^{T_2}\frac{\zeta'}{\zeta}(c+it)A(c+it)A(1-c-it)\rd t
  &= (T_2-T_1)\sum_{1\le n<2N}\frac{b_n a_n}{n}\\
  &\quad +\sum_{1\le n<2N}a_n n^\delta\sum_{\substack{k=1\\ k\ne n}}^\infty b_k k^{-c}\frac{(n/k)^{iT_2}-(n/k)^{iT_1}}{i\log(n/k)}.
\end{align*}
The diagonal sum is bounded by
\[
  (T_2-T_1)\sum_{1\le n<2N}\frac{\log n}{n}
  \le 2T\log(2N)\bigl(1+\log(2N)\bigr)
  \ll T\log^2(2N).
\]
For the off-diagonal sum, note $n^\delta\le(2N)^\delta=e^{1/2}$ and $\abs{(n/k)^{iT_2}-(n/k)^{iT_1}}\le2$, so it suffices to bound $\sum_{k\ne n}\frac{\log k}{k^{1+\delta}\abs{\log(k/n)}}$ uniformly for each $1\le n<2N$. We split $k\ne n$ into three ranges:
\begin{itemize}
  \item $1\le k\le n/2$: here $\abs{\log(k/n)}\ge\log 2$, so $\sum_{k\le n/2}\frac{\log k}{k^{1+\delta}\log 2}\le\frac{1}{\log 2}\sum_{k<2N}\frac{\log k}{k}\ll\log^2(2N)$.
  \item $n/2<k<2n$, $k\ne n$: if $k<n$, then $\log(n/k)\ge(n-k)/n$ and $k^{-1-\delta}\le 2/n$, giving $\frac{1}{k^{1+\delta}\abs{\log(k/n)}}\le\frac{2}{n-k}$; if $k>n$, then $\log(k/n)=\log(1+(k-n)/n)\ge(k-n)/(2n)$ and $k^{-1-\delta}\le 1/n$, giving $\frac{1}{k^{1+\delta}\abs{\log(k/n)}}\le\frac{2}{k-n}$. Since $\log k\le\log(4N)$, this range contributes at most $4\log(4N)(1+\log(2N))\ll\log^2(2N)$.
  \item $k\ge 2n$: here $\abs{\log(k/n)}\ge\log 2$. The function $x\mapsto(\log x)/x^{1+\delta}$ is unimodal on $[1,\infty)$ with maximum $(e(1+\delta))^{-1}\le e^{-1}$, so
  \[
    \sum_{k\ge 2n}\frac{\log k}{k^{1+\delta}\log 2}
    \le \frac{1}{\log 2}\Bigl(\int_1^\infty\frac{\log x}{x^{1+\delta}}\rd x+\frac1e\Bigr)
    = \frac{1}{\log 2}\Bigl(\frac{1}{\delta^2}+\frac1e\Bigr)
    \ll \log^2(2N).
  \]
\end{itemize}
Summing over $1\le n<2N$ bounds the off-diagonal contribution by $O(N\log^2(2N))$, whence $\abs{J_2}\ll(T+N)\log^2(2N)\ll T\log^2(2N)$.

\textbf{Step 5 (assembly).}
Combining Steps~2--4 in \eqref{eq:rect-split} yields
\[
  \sum_{T<\gamma\le 2T}\abs{A(\rho)}^2
  \ll T\log(2T)\log(2N)+T\log^2(2N)+\sqrt{N}\log^2(2T).
\]
Since $T\ge N\ge1$, we have $\log(2N)\le\log(2T)$ and $\sqrt{N}\log^2(2T)\le T\log(2T)\cdot(\log(2T)/\sqrt{T})\ll T\log(2T)\le T\log(2T)\log(2N)$. This proves \cref{lem:shell}.
\end{proof}

\begin{proof}[Proof of \cref{prop:meansq}]
Fix real $N\ge1$, and let $A$ denote either $\AN$ or $\ANsharp$. Both have real coefficients supported on $1\le n<2N$ with $\abs{a_n}\le1$.

\textbf{Low zeros ($\abs\gamma\le N$).}
For $A=\AN$, \cref{lem:mellin} with $k=1$ gives $\abs{\AN(\rho)}^2\le C_1^2(1+\abs\gamma)^2/N^2$. Since $(1+x)^2\le 8(\frac14+x^2)$ for all $x\ge0$, each low zero contributes at most $8C_1^2/N^2$. Covering $[-N,N]$ by at most $2(N+1)$ unit intervals and applying \eqref{eq:zerocount} bounds the number of low zeros by $2C_Z(N+1)\log(2+N)\ll N\log(2N)$, so
\[
  \sum_{\abs\gamma\le N}\frac{\abs{\AN(\rho)}^2}{\abs\rho^2}\ll_w\frac{\log(2N)}{N}\ll_w\frac{\log^2(2N)}{N}.
\]
For $A=\ANsharp$, \cref{lem:sharp} gives $\abs{\ANsharp(\rho)}^2\le C_0^2/N$, so
\[
  \sum_{\abs\gamma\le N}\frac{\abs{\ANsharp(\rho)}^2}{\abs\rho^2}
  \le \frac{C_0^2}{N}\sum_\rho\frac{1}{\abs\rho^2}
  = \frac{C_0^2 k(0)}{N}
  \ll \frac{\log^2(2N)}{N}.
\]

\textbf{High zeros ($\abs\gamma>N$).}
Partition $\set{\abs\gamma>N}$ into dyadic shells $S_j\defeq\set{\rho:T_j<\abs\gamma\le 2T_j}$ with $T_j\defeq 2^j N$ ($j\ge0$).
If $T_j<7$, then $2T_j<14$ and $S_j$ is empty (since $\zeta$ has no nontrivial zeros with $\abs\gamma<14$).
Whenever $T_j\ge7$, \cref{lem:shell} (together with symmetry $\gamma\mapsto-\gamma$ and $\abs{A(\bar\rho)}=\abs{A(\rho)}$) yields
\[
  \sum_{\rho\in S_j}\frac{\abs{A(\rho)}^2}{\abs\rho^2}
  \le \frac{1}{T_j^2}\sum_{\rho\in S_j}\abs{A(\rho)}^2
  \le 2C_{\mathrm{shell}}\,\frac{\log(2T_j)\log(2N)}{T_j}.
\]
Since $\log(2T_j)=j\log 2+\log(2N)\le (j+1)\log(2N)$ and $1/T_j=2^{-j}/N$, summing over $j\ge0$ using $\sum_{j\ge0}(j+1)2^{-j}=4$ gives
\[
  \sum_{\abs\gamma>N}\frac{\abs{A(\rho)}^2}{\abs\rho^2}
  \le 8C_{\mathrm{shell}}\,\frac{\log^2(2N)}{N}.
\]
Adding the low-zero and high-zero bounds completes the proof of \cref{prop:meansq}.
\end{proof}

\subsection{Proof of \texorpdfstring{\cref{prop:meansqmult}}{the multiplicity-weighted proposition}}
\label{sec:proof-meansqmult}

\PropMeansqMult*

\begin{proof}
Fix real $N\ge1$, and let $A$ denote either $\AN$ or $\ANsharp$.
By \eqref{eq:zerocount} applied at $T=\gamma$, all $m_\rho$ copies of a zero $\rho=\frac12+i\gamma$ lie in $[\gamma,\gamma+1]$, so
\begin{equation}\label{eq:mult-bound}
  m_\rho\le C_Z\log(2+\abs\gamma).
\end{equation}

\textbf{Low zeros ($\abs\gamma\le N$).}
For $A=\AN$, \eqref{eq:mult-bound} gives $m_\rho\le C_Z\log(2+N)\ll\log(2N)$, so multiplying the low-zero bound of \cref{prop:meansq} by $C_Z\log(2+N)$ yields $O_w(\log^2(2N)/N)\ll_w\log^3(2N)/N$.
For $A=\ANsharp$, \cref{lem:sharp} gives
\[
  \sum_{\abs\gamma\le N}m_\rho\frac{\abs{\ANsharp(\rho)}^2}{\abs\rho^2}
  \le \frac{C_0^2}{N}\sum_\rho\frac{m_\rho}{\abs\rho^2}
  \ll \frac{1}{N},
\]
where $\sum_\rho m_\rho/\abs\rho^2<\infty$ by \eqref{eq:mult-bound} and \eqref{eq:zerocount} (see Step~2 of \cref{sec:proof-actual}).

\textbf{High zeros ($\abs\gamma>N$).}
On each non-empty dyadic shell $S_j=\set{\rho:T_j<\abs\gamma\le 2T_j}$ ($T_j=2^jN\ge7$), \eqref{eq:mult-bound} gives $m_\rho\le C_Z\log(2+2T_j)\le 2C_Z(j+1)\log(2N)$.
Multiplying the shell estimate from \cref{lem:shell} (which already sums over $\rho$ with multiplicity) by this uniform bound on $m_\rho$ yields
\[
  \sum_{\rho\in S_j}m_\rho\frac{\abs{A(\rho)}^2}{\abs\rho^2}
  \le 2C_Z(j+1)\log(2N)\cdot 2C_{\mathrm{shell}}\frac{(j+1)\log^2(2N)}{2^j N}
  = 4C_Z C_{\mathrm{shell}}\,(j+1)^2 2^{-j}\,\frac{\log^3(2N)}{N}.
\]
Summing over $j\ge0$ using $\sum_{j\ge0}(j+1)^2 2^{-j}=12$ gives at most $48 C_Z C_{\mathrm{shell}}\log^3(2N)/N$.
Adding the low-zero bound finishes the proof.
\end{proof}

%% file: sections/app_positive.tex
\subsection{Proof of \texorpdfstring{\cref{thm:positive}}{the quantitative lower bound theorem}}
\label{sec:proof-positive}

\ThmPositive*

\paragraph{External results.}
\begin{itemize}
\item[(K)] Quantitative Kadec $\frac14$ theorem \citep{Kadec1964}; see \citet[Chapter~1, Section~10, Theorem~14]{Young2001}. Let $u_n(u)\defeq(2\pi)^{-1/2}e^{inu}$ ($n\in\Z$) be the standard orthonormal basis of $L^2(-\pi,\pi)$. If $(\nu_n)_{n\in\Z}$ is a real sequence satisfying $\abs{\nu_n-n}\le D<\frac14$ for all $n\in\Z$, then the bounded linear operator $T$ defined by $Tu_n=(2\pi)^{-1/2}e^{i\nu_n u}$ satisfies
  \[
    \opnorm{\Id-T}\le 1-\cos(\pi D)+\sin(\pi D)<1.
  \]
  In particular, $T$ is invertible with $\opnorm{T^{-1}}\le\bigl(\cos(\pi D)-\sin(\pi D)\bigr)^{-1}$. At $D=\frac1{10}$, $\cos(\pi/10)-\sin(\pi/10)=0.6420\ldots>\frac12$, so $\opnorm{T^{-1}}\le 2$.
\item[(RvM)] Riemann--von Mangoldt formula \citep[Theorem~9.3]{Titchmarsh1986} and Littlewood's bound \citep[Theorem~14.13]{Titchmarsh1986}:
  \[
    N(T)=\frac{T}{2\pi}\log\frac{T}{2\pi e}+\frac78+S(T)+O\Bigl(\frac1T\Bigr),
    \qquad
    S(T)=O\Bigl(\frac{\log T}{\log\log T}\Bigr).
  \]
\end{itemize}

\begin{proof}
Fix $L\ge0$ and $\tau>0$, and put $I\defeq(-L-1,\,2\tau+1)$, $L'\defeq\abs I=L+2\tau+2$, $c\defeq(2\tau-L)/2$ (the centre of $I$), and $\Delta\defeq 2\pi/L'$.
Write $\inner xy\defeq\int x\bar y\rd\mu$ on $\Ltwo$, $\inner xy_I\defeq\int_I x\bar y\rd t$ on $L^2(I)$, and $E_\lambda(t)\defeq e^{i\lambda t}$.

\textbf{Step 1 (the measure $\mu$).}
Every nontrivial zero has the form $\rho=\frac12+i\gamma$ with $\gamma\in\R$ and $\abs\rho^2=\frac14+\gamma^2$.
As checked in Step~0 of \cref{thm:upper}, $\mu$ is a finite positive purely atomic measure.
At each distinct ordinate $\lambda$, $\mu(\set\lambda)=m_\lambda/(\frac14+\lambda^2)\ge(\frac14+\lambda^2)^{-1}$.
By $\zeta(\bar s)=\overline{\zeta(s)}$, $\lambda$ is a zero ordinate if and only if $-\lambda$ is.

\textbf{Step 2 (perturbed lattice and explicit Riesz basis on $L^2(I)$).}
Let $T_*\ge1$ be as in the statement, and set $n_0\defeq\ceil{T_*/\Delta+\frac1{10}}\ge1$.
Then $(n_0-\frac1{10})\Delta\ge T_*\ge1$.
For each integer $n\ge n_0$, the closed interval $[n\Delta-\Delta/10,\,n\Delta+\Delta/10]$ has length $\Delta/5$ and left endpoint at least $T_*$, so by hypothesis it contains a zero ordinate $\lambda_n\ge T_*\ge1$.
Set $\lambda_{-n}\defeq-\lambda_n$ for $n\ge n_0$ (also a zero ordinate by Step~1).
The ordinates $\set{\lambda_n:\abs n\ge n_0}$ are pairwise distinct because the intervals $[n\Delta-\Delta/10,\,n\Delta+\Delta/10]$ are pairwise disjoint, and they satisfy $\abs{\lambda_n}\ge(\abs n-\frac1{10})\Delta\ge1$ for all $\abs n\ge n_0$, so $\sum_{\abs n\ge n_0}\lambda_n^{-2}<\infty$.

Now define the full sequence $(\kappa_n)_{n\in\Z}$ by
\[
  \kappa_n\defeq\begin{cases}
    \lambda_n, & \abs n\ge n_0,\\
    n\Delta, & \abs n<n_0.
  \end{cases}
\]
Setting $\nu_n\defeq\kappa_n/\Delta$, we have $\abs{\nu_n-n}\le\frac1{10}$ for \emph{every} $n\in\Z$.
By (K), the operator $T$ on $L^2(-\pi,\pi)$ mapping $u_n(u)=(2\pi)^{-1/2}e^{inu}$ to $(2\pi)^{-1/2}e^{i\nu_n u}$ is bounded and invertible with $\opnorm{T^{-1}}\le 2$.

Define the unitary map $U:L^2(-\pi,\pi)\to L^2(I)$ by $(U\varphi)(t)\defeq\Delta^{1/2}\varphi\bigl((t-c)\Delta\bigr)$.
Since $\Delta/(2\pi)=1/L'$ and $\nu_n\Delta=\kappa_n$, we have
\[
  v_n(t)\defeq(UTu_n)(t)=\frac{e^{-i\kappa_n c}}{\sqrt{L'}}\,E_{\kappa_n}(t).
\]
For every $g\in L^2(I)$, expanding $T^{-1}U^{-1}g=\sum_{n\in\Z}\tilde d_n(g)u_n$ in $L^2(-\pi,\pi)$ and applying $UT$ yields the $L^2(I)$-convergent expansion
\[
  g=\sum_{n\in\Z}d_n(g)\,E_{\kappa_n},
  \qquad
  d_n(g)\defeq\frac{e^{-i\kappa_n c}}{\sqrt{L'}}\,\tilde d_n(g),
\]
where each $d_n:L^2(I)\to\C$ is a continuous linear functional and
\begin{equation}\label{eq:riesz-l2}
  \sum_{n\in\Z}\abs{d_n(g)}^2
  =\frac{1}{L'}\sum_{n\in\Z}\abs{\tilde d_n(g)}^2
  =\frac{1}{L'}\norm{T^{-1}U^{-1}g}_{L^2(-\pi,\pi)}^2
  \le \frac{4}{L'}\norm{g}_{L^2(I)}^2.
\end{equation}

\textbf{Step 3 (from the finite-codimension subspace $V$ to $\Ltwo$).}
Consider the linear functional $\theta(g)\defeq\sum_{\abs n\ge n_0}d_n(g)/(i\lambda_n)$ on $L^2(I)$, well defined by Cauchy--Schwarz since $(d_n(g))\in\ell^2$ and $\sum_{\abs n\ge n_0}\lambda_n^{-2}<\infty$.
Let $V\subset L^2(I)$ be the closed subspace defined by the $2n_0$ homogeneous linear equations
\[
  d_n(g)=0\quad(\abs n<n_0)
  \qquad\text{and}\qquad
  \theta(g)=0.
\]
For any $g\in V$, we have $g=\sum_{\abs n\ge n_0}d_n E_{\lambda_n}$ in $L^2(I)$ (writing $d_n=d_n(g)$). Put $a_n\defeq d_n/(i\lambda_n)$ for $\abs n\ge n_0$.
\begin{itemize}
  \item By Cauchy--Schwarz, $\sum_{\abs n\ge n_0}\abs{a_n}<\infty$, so $\Phi_g(t)\defeq\sum_{\abs n\ge n_0}a_n e^{i\lambda_n t}$ converges absolutely and uniformly on $\R$.
  \item Let $S_K(t)\defeq\sum_{n_0\le\abs n\le K}a_n e^{i\lambda_n t}$. Then $S_K'=\sum_{n_0\le\abs n\le K}d_n E_{\lambda_n}\to g$ in $L^2(I)$ as $K\to\infty$. Since $0\in I$, for every $t\in I$ we have $S_K(t)-S_K(0)=\int_0^t S_K'\to\int_0^t g$, while $S_K(t)-S_K(0)\to\Phi_g(t)-\Phi_g(0)=\Phi_g(t)-\theta(g)=\Phi_g(t)$. Hence
  \begin{equation}\label{eq:phi-int}
    \Phi_g(t)=\int_0^t g(u)\rd u\qquad\text{for all }t\in I.
  \end{equation}
  \item Define $h_g\in\Ltwo$ by $h_g(\lambda_n)\defeq\overline{a_n}/\mu(\set{\lambda_n})$ for $\abs n\ge n_0$, and $h_g\defeq0$ at every other ordinate. This is well defined because the $\lambda_n$ are distinct zero ordinates. By Step~1, $\abs{\lambda_n}\ge1$, and \eqref{eq:riesz-l2},
  \begin{equation}\label{eq:hg-norm}
    \norm{h_g}_{\Ltwo}^2
    =\sum_{\abs n\ge n_0}\frac{\abs{a_n}^2}{\mu(\set{\lambda_n})}
    \le \sum_{\abs n\ge n_0}\frac{\abs{d_n}^2}{\lambda_n^2}\Bigl(\frac14+\lambda_n^2\Bigr)
    \le \frac54\sum_{\abs n\ge n_0}\abs{d_n}^2
    \le \frac{5}{L'}\norm{g}_{L^2(I)}^2.
  \end{equation}
  \item Since $\mu$ is finite, $h_g\in L^1(\mu)$, and for every $t\in\R$,
  \[
    \inner{e_t}{h_g}=\sum_\gamma\mu(\set\gamma)e^{it\gamma}\overline{h_g(\gamma)}
    =\sum_{\abs n\ge n_0}a_n e^{i\lambda_n t}=\Phi_g(t).
  \]
\end{itemize}

\textbf{Step 4 (explicit step function on $[\tau,2\tau]$ and unitary shift).}
Put $M\defeq 2n_0+1$, and partition $[\tau,2\tau]\subset I$ into $M$ equal subintervals $J_j\defeq[\tau+(j-1)\tau/M,\,\tau+j\tau/M]$ ($j=1,\dots,M$).
Let $\varphi_j\defeq\mathbf 1_{J_j}\in L^2(I)$.
Inside the $M$-dimensional subspace $\spn\set{\varphi_1,\dots,\varphi_M}$, the $2n_0=M-1$ homogeneous linear conditions defining $V$ admit a nontrivial solution $g=\sum_{j=1}^M c_j\varphi_j\in V$, which we normalise by $\sum_{j=1}^M\abs{c_j}^2=1$.
Then:
\begin{enumerate}
  \item $g$ vanishes on $(-L-1,\tau)$, so by \eqref{eq:phi-int}, $\inner{e_t}{h_g}=\Phi_g(t)=0$ for all $t\in[-L,\tau]\subset I$.
  \item $\norm{g}_{L^2(I)}^2=\sum_{j=1}^M\abs{c_j}^2\frac{\tau}{M}=\frac{\tau}{M}$, so \eqref{eq:hg-norm} yields $\norm{h_g}_{\Ltwo}^2\le\frac{5\tau}{L'M}$.
  \item Choose $j_0\in\set{1,\dots,M}$ with $\abs{c_{j_0}}\ge M^{-1/2}$, and let $a_{j_0},b_{j_0}\in[\tau,2\tau]$ be the endpoints of $J_{j_0}$. Since $\Phi_g(b_{j_0})-\Phi_g(a_{j_0})=\int_{J_{j_0}}g=c_{j_0}\tau/M$, at least one endpoint $t_1\in\set{a_{j_0},b_{j_0}}$ satisfies
  \[
    \abs{\inner{e_{t_1}}{h_g}}=\abs{\Phi_g(t_1)}\ge\frac12\abs{c_{j_0}}\frac{\tau}{M}\ge\frac{\tau}{2M^{3/2}}>0.
  \]
  Because $\Phi_g(\tau)=0$, necessarily $t_1\in(\tau,2\tau]$; hence $\delta_1\defeq t_1-\tau\in(0,\tau]$.
\end{enumerate}

Now let $p=\sum_{k=1}^J \alpha_k e_{-s_k}$ be any finite linear combination with $s_k\in[0,L]$.
Multiplication by $e_{\delta_1}$ is unitary on $\Ltwo$, and for every $k$ we have $-L<\delta_1-s_k\le\delta_1\le\tau$, so $\inner{e_{\delta_1}p}{h_g}=0$.
By Cauchy--Schwarz,
\[
  \frac{\tau}{2M^{3/2}}\le\abs{\inner{e_{t_1}}{h_g}}=\abs{\inner{e_{t_1}-e_{\delta_1}p}{h_g}}
  \le \norm{e_{t_1}-e_{\delta_1}p}_{\Ltwo}\norm{h_g}_{\Ltwo}
  =\norm{e_\tau-p}_{\Ltwo}\norm{h_g}_{\Ltwo}.
\]
Squaring, dividing by $\norm{h_g}_{\Ltwo}^2\le 5\tau/(L'M)$, and taking the infimum over $p$ yields
\[
  \sigsq(L,\tau)\ge\frac{\tau^2/(4M^3)}{5\tau/(L'M)}=\frac{\tau L'}{20M^2}=\frac{\tau L'}{20(2n_0+1)^2},
\]
which is \eqref{eq:lower-general}.

\textbf{Step 5 (deduction of parts (i) and (ii)).}
For (i), let $H\defeq\Delta/5=2\pi/(5L')\in(0,1)$ (as $L'>2$).
The function $f(t)\defeq\frac{t}{2\pi}\log\frac{t}{2\pi e}$ has increasing derivative $f'(t)=\frac{1}{2\pi}\log\frac{t}{2\pi}$ on $t>2\pi$, so $f(T+H)-f(T)\ge\frac{H}{2\pi}\log\frac{T}{2\pi}$ for all $T>2\pi$.
By (RvM), there exist absolute constants $C_1\ge1$ and $T_0\ge 100$ such that for all $T\ge T_0$, $\log(T/2\pi)\ge\frac12\log T$ and the remainder in $N(T+H)-N(T)$ has modulus at most $C_1\frac{\log T}{\log\log T}$.
Thus for all $T\ge T_0$,
\[
  N(T+H)-N(T)\ge \frac{H}{4\pi}\log T-C_1\frac{\log T}{\log\log T}.
\]
Choose $T_*\defeq\exp\bigl(\exp(c_0 L')\bigr)$ with $c_0\defeq 20 C_1+\log\log T_0$.
Then for every $T\ge T_*$, we have $T\ge T_0$, $\log\log T\ge 20C_1 L'=\frac{8\pi C_1}{H}$, and $\log T\ge\exp(20L')>16\pi/H$, whence $N(T+H)-N(T)\ge\frac{H}{8\pi}\log T>2$.
Hence every interval $[T,T+\Delta/5]$ with $T\ge T_*$ contains a zero ordinate.
With this $T_*$, we have $2n_0+1\le c_2 L'\exp(\exp(c_0 L'))$ for an absolute constant $c_2>0$.
Setting $X\defeq L+\tau+1\ge1$ (so $L'\le 2X$) and substituting into \eqref{eq:lower-general} gives
\[
  \sigsq(L,\tau)\ge \frac{\tau}{20 c_2^2 L'}\exp\bigl(-2\exp(2c_0 X)\bigr)
  \ge \tau\exp\bigl(-\exp(c X)\bigr)
\]
for a sufficiently large absolute constant $c>0$ (since $X\ge1$).

For (ii), suppose $\gamma_{n+1}-\gamma_n\le B/\log\gamma_n$ for all $n\ge N_1$ (with $\gamma_{N_1}\ge14$).
Let $N_2\ge N_1$ be the smallest index with $\gamma_{N_2}\ge\exp(5B/\Delta)=\exp\bigl(\frac{5B}{2\pi}L'\bigr)$, and set $T_*\defeq\gamma_{N_2}$.
Since $\gamma_{N_2}-\gamma_{N_2-1}\le B/\log 14$ whenever $N_2>N_1$, we have $T_*\le\max(\gamma_{N_1},\,\exp(\frac{5B}{2\pi}L')+B)$.
For any $T\ge T_*$, let $\gamma_n$ be the largest zero ordinate $\le T$; then $n\ge N_2$, so $\gamma_n\ge\exp(5B/\Delta)$, whence $\gamma_{n+1}-\gamma_n\le B/\log\gamma_n\le\Delta/5$, placing $\gamma_{n+1}\in(T,\,T+\Delta/5]$.
Thus $2n_0+1\ll_B L'\exp(\frac{5B}{2\pi}L')$, and substituting into \eqref{eq:lower-general} yields $\sigsq(L,\tau)\ge c_1\tau e^{-c_2(L+\tau)}$ for constants $c_1,c_2>0$ depending only on $B$.
\end{proof}

%% file: sections/app_actual.tex
\subsection{Proof of \texorpdfstring{\cref{thm:actual}}{the theorem on the actual primes}}
\label{sec:proof-actual}

\ThmActual*

\paragraph{External results.}
\begin{itemize}
\item[(E1)] Truncated explicit formula \citep[Theorem~12.5]{MontgomeryVaughan2007}:
  for $c>1$, $x\ge c$, and $T\ge2$, with $\langle x\rangle$ the distance from $x$ to the nearest prime power other than $x$,
  \begin{gather*}
    \psi_0(x)=x-\sum_{\abs\gamma\le T}\frac{x^\rho}\rho-\log2\pi-\tfrac12\log(1-x^{-2})+R(x,T),\\
    R(x,T)\ll(\log x)\min\Bigl(1,\frac x{T\langle x\rangle}\Bigr)+\frac xT(\log xT)^2,
  \end{gather*}
  the sum over zeros counted with multiplicity. Taking $c=2$ and bounding $\min(1,\cdot)\le1$, $\abs{\psi(x)-\psi_0(x)}\le\frac12\log x$, and $\abs{\log 2\pi+\frac12\log(1-x^{-2})}\le 3\log x$ for $x\ge2$ yields an absolute constant $C_D>0$ such that for all real $x\ge2$ and $T\ge2$,
  \begin{equation}\label{eq:explicit}
    \Bigl|\psi(x)-x+\sum_{\abs\gamma\le T}\frac{x^\rho}\rho\Bigr|\le C_D\Bigl(\frac xT\log^2(xT)+\log x\Bigr).
  \end{equation}
\item[(E2)] The zero count \eqref{eq:zerocount}.
\item[(E4)] \citet[Proposition~6.1, eq.~(6.2)]{MatsumotoSuzuki2024Mscrew}: for $X>1$,
  \begin{multline*}
    \sum_\rho\frac{X^\rho}{\rho(1-\rho)}=\sum_{n\le X}\Lambda(n)\Bigl(\frac Xn-1\Bigr)+(1+\gamma_E)X-X\log X\\
    +1-\log2\pi-\tfrac12\log(1-X^{-2})-\tfrac X2\log\frac{X+1}{X-1}.
  \end{multline*}
  Since $\re\rho=\frac12$, the zero sum converges uniformly on bounded $X$-intervals; letting $X\to1^+$ gives $\sum_\rho 1/(\rho(1-\rho))=2+\gamma_E-\log(4\pi)=0.0461914\ldots$
\item[(F)] Fej\'er kernel transform: $\int_\R\bigl(\frac{\sin(t/2)}{t/2}\bigr)^2e^{-i\xi t}\rd t=2\pi(1-\abs\xi)_+$.
\end{itemize}
We also use \cref{prop:meansq,prop:meansqmult}. Our proof is self-contained (requiring no Besicovitch almost-periodicity theory): we prove a general mean-value lemma (Steps~2--7) for an arbitrary finite Dirichlet polynomial and specialise it to $\AN$, $\ANsharp$, and $1$ in Steps~8--9.

\begin{proof}
Every nontrivial zero is $\rho=\frac12+i\gamma$ with $\gamma\in\R$, $\abs\rho^2=\frac14+\gamma^2$, and $m_\gamma\defeq m_\rho$. Sums over $\rho$ count zeros with multiplicity.

\textbf{Step 0 (general setting).} Let $M\ge1$ be an integer and $q=(q_1,\dots,q_M)\in\C^M$. Put $\norm q_1\defeq\sum_{n=1}^M\abs{q_n}$ and $D_q(s)\defeq\sum_{n=1}^M q_n n^{-s}$. For real $v$ put
\[
  E(v)\defeq e^{-v/2}\bigl(\psi(e^v)-e^v\bigr)
  \qquad(\text{so }E(v)=-e^{v/2}\text{ for }v<\log 2),
\]
and for $u\ge0$ set $f_q(u)\defeq\sum_{n=1}^M q_n n^{-1/2}E(u-\log n)$. Then $f_q$ is bounded and piecewise continuous on every bounded interval, and $\abs{D_q(\rho)}\le\norm q_1$.

\emph{General lemma (proved in Steps~2--7).} The limit $\lim_{U\to\infty}\frac1U\int_0^U\abs{f_q(u)}^2\rd u$ exists and equals
\[
  \mc M_q\defeq\sum_{\gamma\ \mathrm{distinct}}\frac{m_\gamma^2\abs{D_q(\frac12+i\gamma)}^2}{\frac14+\gamma^2}
  =\sum_\rho m_\rho\frac{\abs{D_q(\rho)}^2}{\abs\rho^2}<\infty.
\]

\textbf{Step 1 (change of variables and specialisation).} Fix real $N\ge1$.
For the smooth predictor, take $M\defeq\ceil{2N}-1\ge1$ and $q_n\defeq\varepsilon(n)w(n/N)$, so $D_q=\AN$ and $\norm q_1<2N$; for the sharp predictor, take $M\defeq\floor{N}\ge1$ and $q_n\defeq\varepsilon(n)$, so $D_q=\ANsharp$ and $\norm q_1\le N$.
Since $e^{-u/2}\bigl(\psi(e^u/n)-e^u/n\bigr)=n^{-1/2}E(u-\log n)$ for all $u\ge0$ and $1\le n\le M$ (including $e^u/n<2$), we have $e^{-u/2}\DeltaN(e^u)=f_q(u)$ in the smooth case and $e^{-u/2}\DeltaNsharp(e^u)=f_q(u)$ in the sharp case.
Substituting $x=e^u$ ($\rd x/x^2=e^{-u}\rd u$, $U\defeq\log X$) yields
\[
  \frac1{\log X}\int_1^X\abs{\DeltaN(x)}^2\,\frac{\rd x}{x^2}
  =\frac1U\int_0^U\abs{f_q(u)}^2\rd u,
\]
and identically for $\DeltaNsharp$.

\textbf{Step 2 (convergence of the zero sums).}
Grouping zeros by $k\defeq\floor{\abs\gamma}$ and applying \eqref{eq:zerocount} gives at most $2C_Z\log(3+k)$ zeros in each group, each with $\abs\rho^2\ge\frac14+k^2$ and $\log(3+\abs\gamma)\le\log(4+k)$. Hence
\[
  \Sigma_0\defeq\sum_\rho\frac{\log(3+\abs\gamma)}{\abs\rho^2}
  \le \sum_{k\ge0}\frac{2C_Z\log(3+k)\log(4+k)}{\frac14+k^2}<\infty,
\]
so the tails $\Sigma(T_0)\defeq\sum_{\abs\gamma\ge T_0}\log(3+\abs\gamma)/\abs\rho^2$ tend to $0$ as $T_0\to\infty$.
Since $m_\rho\le C_Z\log(2+\abs\gamma)$ by \eqref{eq:zerocount} at $T=\gamma$ and $\abs{D_q(\rho)}\le\norm q_1$, we have $\mc M_q\le C_Z\norm q_1^2\Sigma_0<\infty$. Grouping the $m_\rho$ copies of each distinct zero gives the identity between the two expressions for $\mc M_q$.

\textbf{Step 3 (local mean value inequality over zeros).}
We claim that for any finite sub-list $\mc F$ of the zeros (with multiplicity), any complex $a_\rho$ ($\rho\in\mc F$), and any $V\in\R$,
\[
  \int_V^{V+1}\Bigl|\sum_{\rho\in\mc F}a_\rho e^{i\gamma v}\Bigr|^2\rd v
  \le c_*\sum_{\rho\in\mc F}\abs{a_\rho}^2\log(3+\abs\gamma),
  \qquad c_*\defeq\frac{4\pi C_Z}{0.979}.
\]
Indeed, let $\mc K(t)\defeq\bigl(\sin(t/2)/(t/2)\bigr)^2$ ($\mc K(0)=1$). Then $\mc K\ge0$, $\hat{\mc K}(\xi)=2\pi(1-\abs\xi)_+$ by (F), and for $\abs t\le\frac12$, $\mc K(t)\ge\mc K(\frac12)=(4\sin\frac14)^2=0.9793\ldots>0.979$. With $v_0\defeq V+\frac12$ and $S(v)\defeq\sum_{\rho\in\mc F}a_\rho e^{i\gamma v}$,
\[
  0.979\int_V^{V+1}\abs S^2\le\int_\R\mc K(v-v_0)\abs{S(v)}^2\rd v
  =\sum_{\rho,\rho'\in\mc F}a_\rho\overline{a_{\rho'}}\,e^{i(\gamma-\gamma')v_0}\,\hat{\mc K}(\gamma'-\gamma).
\]
Using $\abs{\hat{\mc K}(\gamma'-\gamma)}\le 2\pi\,\mathbf 1_{\abs{\gamma-\gamma'}<1}$ and $\abs{a_\rho}\abs{a_{\rho'}}\le\frac12(\abs{a_\rho}^2+\abs{a_{\rho'}}^2)$, the right-hand side is at most $2\pi\sum_{\rho\in\mc F}\abs{a_\rho}^2\,\#\set{\rho'\in\mc F:\abs{\gamma'-\gamma}<1}$. Covering $(\gamma-1,\gamma+1)$ by $[\gamma-1,\gamma]\cup[\gamma,\gamma+1]$ and applying \eqref{eq:zerocount} bounds the inner count by $2C_Z\log(3+\abs\gamma)$, proving the claim.

\textbf{Step 4 (explicit formula on unit windows).}
Let $K_0\defeq\ceil{\log(2M)}\ge1$. Fix an integer $k\ge K_0$, put $T_k\defeq e^{k+1}>2$, and let $u\in[k,k+1]$. For every $1\le n\le M$, $x\defeq e^u/n$ satisfies $2\le e^k/M\le x\le e^{k+1}=T_k$. Applying \eqref{eq:explicit} at $T=T_k$, multiplying by $e^{-(u-\log n)/2}=n^{1/2}e^{-u/2}\le n^{1/2}e^{-k/2}$, and summing against $q_n n^{-1/2}$ yields
\[
  f_q(u)=-\sum_{\abs\gamma\le T_k}\frac{D_q(\rho)e^{i\gamma u}}\rho+r_k(u),
  \qquad
  \abs{r_k(u)}\le B_k\defeq 5C_D\norm q_1(k+1)^2 e^{-k/2},
\]
with $\sum_{k\ge K_0}B_k^2<\infty$.

\textbf{Step 5 (tail bound uniform in $k$).}
Fix $T_0\ge1$ and set $P_{T_0}(u)\defeq-\sum_{\abs\gamma<T_0}D_q(\rho)e^{i\gamma u}/\rho$.
For $k\ge k_1\defeq\max(K_0,\ceil{\log T_0})$, we have $T_k=e^{k+1}>T_0$, and on $[k,k+1]$ Step~4 gives $f_q-P_{T_0}=Q_k+r_k$ with $Q_k(u)\defeq-\sum_{T_0\le\abs\gamma\le T_k}D_q(\rho)e^{i\gamma u}/\rho$.
By Step~3 with $\abs{a_\rho}^2=\abs{D_q(\rho)}^2/\abs\rho^2\le\norm q_1^2/\abs\rho^2$,
\[
  \int_k^{k+1}\abs{Q_k}^2\le c_*\norm q_1^2\,\Sigma(T_0),
\]
uniformly in $k$, whence $\int_k^{k+1}\abs{f_q-P_{T_0}}^2\le 2c_*\norm q_1^2\Sigma(T_0)+2B_k^2$.

\textbf{Step 6 (mean value of $P_{T_0}$).}
Grouping equal ordinates gives $P_{T_0}(u)=\sum_{\gamma\in\mc O}c_\gamma e^{i\gamma u}$, where $\mc O$ is the finite set of distinct ordinates with $\abs\gamma<T_0$ and $c_\gamma\defeq-m_\gamma D_q(\frac12+i\gamma)/(\frac12+i\gamma)$.
Since $\abs{\int_0^U e^{i(\gamma-\gamma')u}\rd u}\le 2/\abs{\gamma-\gamma'}$ for $\gamma\ne\gamma'$ and $\mc O$ is finite,
\[
  \lim_{U\to\infty}\frac1U\int_0^U\abs{P_{T_0}}^2\rd u
  =\mc M_q(T_0)\defeq\sum_{\gamma\in\mc O}\frac{m_\gamma^2\abs{D_q(\frac12+i\gamma)}^2}{\frac14+\gamma^2},
\]
and $\mc M_q(T_0)\uparrow\mc M_q$ as $T_0\to\infty$.

\textbf{Step 7 (assembly of the general lemma).}
Write $\norm h_U\defeq\bigl(\frac1U\int_0^U\abs h^2\bigr)^{1/2}$. For $U\ge k_1+1$, splitting $[0,U]$ into $[0,k_1]$, $[k,k+1]$ ($k_1\le k<\floor U$), and $[\floor U,U]$ and applying Step~5 gives
\[
  \int_0^U\abs{f_q-P_{T_0}}^2\le\int_0^{k_1}\abs{f_q-P_{T_0}}^2+(U-k_1+1)\cdot 2c_*\norm q_1^2\Sigma(T_0)+2\sum_{k\ge K_0}B_k^2.
\]
Dividing by $U$ and taking $U\to\infty$ gives $\limsup_{U\to\infty}\norm{f_q-P_{T_0}}_U\le\delta(T_0)\defeq\bigl(2c_*\norm q_1^2\Sigma(T_0)\bigr)^{1/2}$.
By the reverse triangle inequality and Step~6,
\[
  \sqrt{\mc M_q(T_0)}-\delta(T_0)\le\liminf_{U\to\infty}\norm{f_q}_U\le\limsup_{U\to\infty}\norm{f_q}_U\le\sqrt{\mc M_q(T_0)}+\delta(T_0).
\]
Letting $T_0\to\infty$ ($\mc M_q(T_0)\to\mc M_q$ and $\delta(T_0)\to0$ by Step~2) proves $\lim_{U\to\infty}\frac1U\int_0^U\abs{f_q}^2\rd u=\mc M_q$.

\textbf{Step 8 (the smooth and sharp Chebyshev predictors).}
Applying the general lemma via Step~1 to $D_q=\AN$ and $D_q=\ANsharp$ yields the stated limit identities for $\DeltaN$ and $\DeltaNsharp$.
Invoking \cref{prop:meansqmult} bounds both limits by $C'_w\log^3(2N)/N$ and $C'_{\sharp}\log^3(2N)/N$, respectively.
If all zeros are simple ($m_\rho\equiv1$), the limits reduce to $\sum_\rho\abs{\AN(\rho)}^2/\abs\rho^2=\int_\R\abs{\AN(\frac12+i\gamma)}^2\rd\mu(\gamma)$ (respectively with $\ANsharp$), bounded by $C_w\log^2(2N)/N$ (respectively $C_{\sharp}\log^2(2N)/N$) by \cref{prop:meansq}.

\textbf{Step 9 (the trivial predictor).}
Taking $M=1$ and $q_1=1$ ($f_q=E$, $D_q=1$) reproduces Cram\'er's formula \citep[Theorem~13.6]{MontgomeryVaughan2007}:
\[
  \lim_{X\to\infty}\frac1{\log X}\int_1^X\abs{\psi(x)-x}^2\,\frac{\rd x}{x^2}
  =\sum_\rho\frac{m_\rho}{\abs\rho^2}
  \ge \sum_\rho\frac{1}{\rho(1-\rho)}
  =2+\gamma_E-\log(4\pi)=0.0461914\ldots,
\]
using $m_\rho\ge1$, $1-\rho=\bar\rho$, and (E4).
\end{proof}

%% file: main.bbl
\begin{thebibliography}{23}
\providecommand{\natexlab}[1]{#1}
\providecommand{\url}[1]{\texttt{#1}}
\expandafter\ifx\csname urlstyle\endcsname\relax
  \providecommand{\doi}[1]{doi: #1}\else
  \providecommand{\doi}{doi: \begingroup \urlstyle{rm}\Url}\fi

\bibitem[Akbary et~al.(2014)Akbary, Ng, and Shahabi]{AkbaryNgShahabi2014}
Amir Akbary, Nathan Ng, and Majid Shahabi.
\newblock Limiting distributions of the classical error terms of prime number
  theory.
\newblock \emph{Q. J. Math.}, 65\penalty0 (3), 2014.
\newblock arXiv:1306.1657.

\bibitem[Alp{\"o}ge(2026)]{Alpoge2026remark}
Levent Alp{\"o}ge.
\newblock A remark on the {R}iemann hypothesis.
\newblock Preprint and Lean~4 formalization, \url{https://alpo.ge/remark.pdf},
  2026.

\bibitem[Alp{\"o}ge and {Claude}(2026)]{AlpogeLean2026}
Levent Alp{\"o}ge and {Claude}.
\newblock The {G}eneralized {R}iemann {H}ypothesis for {D}irichlet
  {$L$}-functions, in {L}ean 4.
\newblock Lean~4 repository (readable edition),
  \url{https://github.com/lsernau/grh-lean}, 2026.

\bibitem[{Axiom Math}(2026)]{AxiomMath2026ERH}
{Axiom Math}.
\newblock Report: {T}he extended {R}iemann hypothesis for {D}edekind zeta
  functions of totally real fields.
\newblock Hexagon preprint 2611.01389v1, 2026.

\bibitem[Babayan and Ginovyan(2023)]{BabayanGinovyan2023survey}
Nikolay~M. Babayan and Mamikon~S. Ginovyan.
\newblock Asymptotic behavior of the prediction error for stationary sequences.
\newblock \emph{Probability Surveys}, 20, 2023.
\newblock \doi{10.1214/23-PS21}.

\bibitem[Bingham(2021)]{Bingham2021prediction}
N.~H. Bingham.
\newblock Prediction theory in continuous time, 2021.
\newblock Preprint, arXiv:2111.08560.

\bibitem[Cram{\'e}r(1922)]{Cramer1922}
Harald Cram{\'e}r.
\newblock Ein mittelwertsatz in der primzahltheorie.
\newblock \emph{Math. Z.}, 12:\penalty0 147--153, 1922.

\bibitem[Diamond and Erd{\H{o}}s(1980)]{DiamondErdos1980}
Harold~G. Diamond and Paul Erd{\H{o}}s.
\newblock On sharp elementary prime number estimates.
\newblock \emph{Enseign. Math. (2)}, 26\penalty0 (3-4):\penalty0 313--321,
  1980.

\bibitem[Doob(1953)]{Doob1953}
J.~L. Doob.
\newblock \emph{Stochastic Processes}.
\newblock Wiley, 1953.

\bibitem[Dym and McKean(1976)]{DymMcKean1976}
H.~Dym and H.~P. McKean.
\newblock \emph{Gaussian Processes, Function Theory, and the Inverse Spectral
  Problem}.
\newblock Academic Press, 1976.

\bibitem[Elkies(2019)]{ElkiesMath229Chebyshev}
Noam~D. Elkies.
\newblock Math 229: {\v{C}}eby{\v{s}}ev (and von {M}angoldt and {S}tirling).
\newblock Lecture notes, Harvard,
  \url{https://people.math.harvard.edu/~elkies/M229.19/chebi.pdf}, 2019.

\bibitem[Gonek(1993)]{Gonek1993}
Steven~M. Gonek.
\newblock An explicit formula of {L}andau and its applications to the theory of
  the zeta-function.
\newblock In \emph{A Tribute to {E}mil {G}rosswald: Number Theory and Related
  Analysis}, volume 143 of \emph{Contemp. Math.}, pages 395--413. Amer. Math.
  Soc., Providence, RI, 1993.

\bibitem[Kadec(1964)]{Kadec1964}
M.~I. Kadec.
\newblock The exact value of the {P}aley--{W}iener constant.
\newblock \emph{Sov. Math. Dokl.}, 5:\penalty0 559--561, 1964.

\bibitem[Krein(1954)]{Krein1954}
M.~G. Krein.
\newblock On a fundamental approximation problem in the theory of extrapolation
  and filtration of stationary random processes.
\newblock \emph{Doklady Akad. Nauk SSSR}, 94:\penalty0 13--16, 1954.
\newblock English transl. Amer. Math. Soc. Selected Transl. Math. Stat. Prob. 4
  (1964) 127--131.

\bibitem[Landau(1967)]{Landau1967}
H.~J. Landau.
\newblock Necessary density conditions for sampling and interpolation of
  certain entire functions.
\newblock \emph{Acta Mathematica}, 117:\penalty0 37--52, 1967.
\newblock \doi{10.1007/BF02395039}.

\bibitem[Matsumoto and Suzuki(2024)]{MatsumotoSuzuki2024Mscrew}
Kohji Matsumoto and Masatoshi Suzuki.
\newblock {$M$}-functions and screw functions originating from {G}oldbach's
  problem and zeros of the {R}iemann zeta function, 2024.
\newblock Preprint, arXiv:2409.00888.

\bibitem[Montgomery and Vaughan(1974)]{MontgomeryVaughan1974}
H.~L. Montgomery and R.~C. Vaughan.
\newblock Hilbert's inequality.
\newblock \emph{J. London Math. Soc. (2)}, 8:\penalty0 73--82, 1974.
\newblock \doi{10.1112/jlms/s2-8.1.73}.

\bibitem[Montgomery and Vaughan(2007)]{MontgomeryVaughan2007}
Hugh~L. Montgomery and Robert~C. Vaughan.
\newblock \emph{Multiplicative Number Theory I. Classical Theory}, volume~97 of
  \emph{Cambridge Studies in Advanced Mathematics}.
\newblock Cambridge University Press, 2007.

\bibitem[Suzuki(2022)]{Suzuki2022screw}
Masatoshi Suzuki.
\newblock Aspects of the screw function corresponding to the {R}iemann
  zeta-function, 2022.
\newblock Preprint, arXiv:2206.03682.

\bibitem[Suzuki(2026)]{Suzuki2026localWeil}
Masatoshi Suzuki.
\newblock The local {W}eil explicit formula and related structures, 2026.
\newblock Preprint, arXiv:2611.33001.

\bibitem[Tchebichef(1852)]{Chebyshev1852}
P.~L. Tchebichef.
\newblock M{\'e}moire sur les nombres premiers.
\newblock \emph{J. Math. Pures Appl.}, 17:\penalty0 366--390, 1852.
\newblock Also M{\'e}m. pr{\'e}sent{\'e}s {\`a} l'Acad. Imp. Sci.
  St.-P{\'e}tersbourg 7 (1854), 15--33.

\bibitem[Titchmarsh(1986)]{Titchmarsh1986}
E.~C. Titchmarsh.
\newblock \emph{The Theory of the Riemann Zeta-Function}.
\newblock Clarendon Press, Oxford, 2nd edition, 1986.
\newblock Revised by D. R. Heath-Brown.

\bibitem[Young(2001)]{Young2001}
Robert~M. Young.
\newblock \emph{An Introduction to Nonharmonic Fourier Series}, volume~93 of
  \emph{Pure and Applied Mathematics}.
\newblock Academic Press, San Diego, revised first edition, 2001.

\end{thebibliography}
